\pdfoutput=1
\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!60!black,citecolor=blue!60!black,urlcolor=blue!60!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{computation}{Computation}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\KGC}{K_G^{\C}}
\newcommand{\KGR}{K_G^{\R}}
\newcommand{\gd}{\gamma^\dagger}
\newcommand{\ph}{\operatorname{ph}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\gC}{\gamma_{\C}}
\newcommand{\gCC}{\gamma_{\C^2}}
\newcommand{\wick}[1]{{:}\,#1\,{:}}
\newcommand{\lone}[1]{\|#1\|_1}
\newcommand{\Scl}{\mathcal{S}}
\newcommand{\Om}{\Omega}
\newcommand{\sA}{\mathsf{A}}
\newcommand{\sB}{\mathsf{B}}
\newcommand{\sC}{\mathsf{C}}
\newcommand{\sZ}{\mathsf{Z}}
\newcommand{\sT}{\mathsf{T}}
\newcommand{\sE}{\mathsf{E}}

\newcommand{\Tcell}{T_{\mathrm{cell}}}
\newcommand{\Trot}{T_{\mathrm{rot}}}
\newcommand{\ftig}{f_{\mathrm{tig}}}
\newcommand{\gtig}{g_{\mathrm{tig}}}
\newcommand{\fsm}{f_{\mathrm{sm}}}
\newcommand{\ccert}{c_{\mathrm{cert}}}
\newcommand{\dcert}{\delta_{\mathrm{cert}}}
\DeclareMathOperator{\RePart}{Re}
\DeclareMathOperator{\ImPart}{Im}
\DeclareMathOperator{\diag}{diag}

\title[Haagerup's value is a strict upper bound for \texorpdfstring{$\KGC$}{KGC}]{Haagerup's Value Is a Strict Upper Bound for the Complex Grothendieck Constant}
\author{Alin Galatan}
\email{alin.galatan@gmail.com}
\date{November 2026, revised December 2026}
\hypersetup{pdfsubject={A certified bound for the complex Grothendieck constant},pdfkeywords={Grothendieck inequality, Haagerup, Gaussian rounding, Lean 4},pdftitle={Haagerup's Value Is a Strict Upper Bound for the Complex Grothendieck Constant},pdfauthor={Alin Galatan}}

\thanks{As of 19 December 2026, the broader Lean development at \url{https://github.com/agalatan/grothendieck-lean} proves $1.402258124<\KGC\le1.4043353147$ using separate certificates. This paper gives a self-contained proof of the comparison with Haagerup's value.}
\begin{document}

\begin{abstract}
We prove that the complex Grothendieck constant satisfies
\[
  \KGC \le 1.40456 < 1/\gd,\qquad
  \gd=\int_0^{\pi/2}\frac{\cos^2 t}{\sqrt{1+\sin^2 t}}\,dt .
\]
This improves on Haagerup's 1987 bound $1.404909\ldots$~\cite{Haa87} and the recent bound $1.404898\ldots$ of Heilman, Jones, and Malavolta~\cite{HJM26}.
It shows that $1/\gd$, which Haagerup~\cite[p.~202]{Haa87} mentioned as a perhaps more plausible candidate for $\KGC$, is a strict upper bound.
We identify an obstruction to improving on this value by Gaussian phase rounding.
For every polynomial preprocessor in our class, the alternating sum of the correlation coefficients is at most $\gd$, and this constraint persists under mixing.
A map on two complex Gaussian coordinates, paired with its reflection in one coordinate, has a larger alternating sum.
Its first two coefficients explain why reflection alone still falls short.
We combine two channels from this pair with four others so that their nonlinear terms nearly cancel.
Lean~4 verifies the bound, the obstructions and the finite computations using only the three standard axioms.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Grothendieck's inequality}
For a complex $m\times n$ matrix $A=(A_{rs})$, with $m,n\ge1$, compare the two suprema
\begin{equation}\label{eq:CV-def}
  V(A)=\sup_{\|u_r\|,\|v_s\|\le1}
  \Bigl|\sum_{r,s}A_{rs}\langle u_r,v_s\rangle\Bigr|,
  \qquad
  C(A)=\sup_{|\epsilon_r|,|\delta_s|\le1}
  \Bigl|\sum_{r,s}A_{rs}\overline{\epsilon_r}\,\delta_s\Bigr|.
\end{equation}
In $V(A)$ the vectors lie in an arbitrary complex Hilbert space, with the inner product conjugate-linear in its first variable.
In $C(A)$ the variables are complex scalars.

We can restrict both suprema to unit norms.
For scalars, maximize in one variable at a time on the boundary of the disk.
For vectors, adjoin two orthogonal coordinates and replace
\[
 u_r\ \mapsto\ (u_r,\sqrt{1-\|u_r\|^2},0),\qquad
 v_s\ \mapsto\ (v_s,0,\sqrt{1-\|v_s\|^2}).
\]
All cross inner products are unchanged.
The new vectors span a finite-dimensional space, so unit vectors in $\C^N$ with $N\ge1$ suffice.

The question is how much one gains by allowing vectors in place of scalars.
Grothendieck's inequality~\cite{Gro53} says that a single finite constant $K$ suffices in
\begin{equation}\label{eq:groth-def}
  V(A)\le K\,C(A)\qquad\text{for every }m,n\ge1\text{ and every }A .
\end{equation}
The infimum of these constants is the complex Grothendieck constant $\KGC$.
Replacing $\C$ by $\R$ defines $\KGR$ (see Pisier's survey~\cite{Pis12}).
The table lists successive upper bounds for $\KGC$.
\begin{center}\footnotesize
\begin{tabular}{@{}lll@{}}
\toprule
Year & Reference & Upper bound \\
\midrule
1953 & Grothendieck~\cite{Gro53} & $\KGC < \infty$ \\
1978 & Pisier~\cite{Pis78} & $\KGC \le e^{1-\gamma} = 1.5262\ldots$ \\
1987 & Haagerup~\cite{Haa87} & $\KGC \le 1/\gamma_H = 1.40490913\ldots$ \\
Sep 2026 & Heilman, Jones, Malavolta~\cite{HJM26} & $\KGC < 1.404898554746$ \\
Nov 2026 & \textbf{this paper (Theorem~\ref{thm:main})} & $\mathbf{\KGC \le 1.40456 < 1/\gd \approx 1.404576}$ \\
\bottomrule
\end{tabular}
\end{center}
Here $\gamma$ is Euler's constant, and $\gamma_H$ and $\gd$ are defined in Section~\ref{sec:haagerup-val}.
Over $\R$, Krivine conjectured equality in his bound $\KGR\le\pi/(2\ln(1+\sqrt2))$~\cite{Kri77,Kri79}.
Braverman, Makarychev, Makarychev, and Naor~\cite{BMMN11} proved strict inequality by rounding two Gaussian coordinates.

\subsection{Haagerup's value and the result}\label{sec:haagerup-val}
Haagerup~\cite{Haa87} adapted Krivine's method to complex Gaussian rounding.
The rounding map keeps the phase of a complex number, $\ph(z)=z/|z|$ for $z\ne0$, with $\ph(0)=0$.
For a Gaussian pair $(X,Y)$ with \emph{real} correlation $t\in[-1,1]$ (Definition~\ref{def:pair}),
\begin{equation}\label{eq:phi-haagerup}
  \varphi(t) := \E\!\left[\overline{\ph(X)}\,\ph(Y)\right]
  = \frac{\pi}{4}\, t \, {}_2F_1\!\left(\tfrac{1}{2}, \tfrac{1}{2}; 2; t^2\right)
  = \sum_{k=0}^\infty r_k \, t^{2k+1},
  \quad
  r_k := \frac{\pi}{4(k+1)}\binom{2k}{k}^{\!2} 16^{-k} .
\end{equation}
Thus $r_0=\pi/4$ and $r_{k+1}/r_k=(2k+1)^2/(4(k+1)(k+2))$.
Writing $\varphi^{-1}(u)=\sum_{k\ge0}b_k u^{2k+1}$ near zero, Haagerup obtained
$\KGC\le1/\gamma_H=1.4049091327\ldots$, where $\gamma_H=0.7117898066\ldots$ solves
$\sum_{k\ge0}|b_k|\gamma_H^{2k+1}=1$.

Since $r_k\ge0$ and $\sum_k r_k=\varphi(1)=\E[|\ph(X)|^2]=1$, the series defines $\varphi$ on the closed complex unit disk.
Put
\begin{equation}\label{eq:gd-def}
  \gd:=\int_0^{\pi/2} \frac{\cos^2 t}{\sqrt{1+\sin^2 t}}\,dt
       \approx 0.711959,\qquad
  \frac1{\gd}\approx 1.404576 .
\end{equation}
At $\ii$ the series gives $\varphi(\ii)=\ii\sum_k(-1)^k r_k=\ii\gd$.
The integral identity follows from the proof of Proposition~\ref{prop:phase-ceiling} with $\tau=1$.
For a Gaussian pair with complex correlation $\zeta$, rotation of the second variable instead gives
$\E[\overline{\ph(X)}\,\ph(Y)]=\sum_k r_k\zeta|\zeta|^{2k}$.
At $\zeta=\ii$ this correlation is $\ii$, as is also clear from $Y=\ii X$ almost surely.

Haagerup~\cite[p.~202]{Haa87} remarked that $1/\gamma_H$ is probably not sharp and called $1/\gd$ ``a perhaps more plausible candidate'' for $\KGC$.
We call $1/\gd$ \emph{Haagerup's value}.

Heilman, Jones, and Malavolta~\cite{HJM26} obtained the first improvement on Haagerup's upper bound,
\[
  1.4<\KGC<1.404898554746<1/\gamma_H-10^{-5}.
\]
Their construction combines five preprocessed phase kernels with a sixth kernel built from perturbed phase functions, related to the rounding of Naor, Regev, and Vidick~\cite{NRV14}.
Their lower bound improves on Davie's $1.33807$~\cite{Dav84} and the bound $1.35584$ of Guo, Fang, and Lu~\cite{GFL26}.

\begin{theorem}\label{thm:main}
The complex Grothendieck constant satisfies
\[
  \KGC \;\le\; 1.40456
  \;<\; \frac{1}{\gd} .
\]
\end{theorem}

Thus $\KGC$ is strictly below Haagerup's value.
Lemma~\ref{lem:gd-upper} places $1/\gd$ between $1.4045758$ and $1.4045760$.
The exact rational bound in Theorem~\ref{thm:cert} is $1.4045583894\ldots$ before rounding.

\subsection{Overview of the proof}\label{sec:overview}
We first explain how the correlation of a rounding scheme gives a bound on $\KGC$. This will reveal both the limitation of phase rounding and the reason to try reflection.
Given unit vectors $u_r,v_s$ with $\zeta_{rs}=\langle u_r,v_s\rangle$, a Gaussian rounding scheme produces random scalars $Z_r,Z'_s$ in the closed unit disk.
We call the scheme a \emph{channel} if its correlations have the form
\[
 \E[\overline{Z_r}\,Z'_s]
    =\sum_{k\ge0} h_k\,\zeta_{rs}|\zeta_{rs}|^{2k},
\qquad h_k\in\R,\quad \sum_k|h_k|<\infty.
\]
We seek a large linear coefficient $h_0$ and small higher coefficients.

\emph{What a channel proves.}
The rounded bilinear form has modulus at most $C(A)$.
Each monomial $\zeta_{rs}|\zeta_{rs}|^{2k}$ is itself an inner product of unit vectors, by taking tensor powers.
We can therefore move the higher terms to the other side at a cost of at most $\sum_{k\ge1}|h_k|\,V(A)$.
This gives
\[
  D(h)\,V(A)\le C(A),\qquad D(h):=h_0-\sum_{k\ge1}|h_k|.
\]
We call $D(h)$ the \emph{slope}. A slope of at least $1/1.40456$ gives the upper bound on $\KGC$ in Theorem~\ref{thm:main}.

\emph{Why phase rounding falls short.}
A random choice of channel averages the coefficients before we take their absolute values. Opposite signs can therefore cancel, raising the slope.
The alternating sum $W(h)=\sum_{k\ge0}(-1)^k h_k$ behaves differently.
It averages exactly under mixing and bounds $D(h)$ from above.
For ordinary phase rounding $W(r)=\gd$ by the proof of Proposition~\ref{prop:phase-ceiling} with $P=1$.
Even if we first replace $\zeta$ by $\zeta P(|\zeta|^2)$, with $P$ a real polynomial whose coefficients have absolute sum at most one, the alternating sum is at most $\gd$.
To get past $1/\gd$ by transfer we therefore need at least one channel with $W(h)>\gd$.

\emph{What reflection changes.}
Inspired by the two-coordinate rounding of Braverman, Makarychev, Makarychev, and Naor~\cite{BMMN11}, we pair a map $\ftig$ on $\C^2$ with its reflection $\gtig(z_1,z_2)=\ftig(-z_1,z_2)$.
Reflection reverses the signs of the contributions to $W$ from Hermite components of odd degree in the first coordinate.
For our map this gives $W>0.712901$ (Remark~\ref{rem:W-tig}).
Yet the reflected pair on its own has too small a slope, even if we vary its common polynomial preprocessor (Section~\ref{sec:why-mix}).
We give two channels built from this pair about $5.65\%$ of the total weight.
Three channels from a smoothed map $\fsm$ and one phase channel cancel most of the higher coefficients.
The resulting mixture $H$ satisfies
\[
  D(H)>0.7119675532>\gd .
\]
The order of the estimates matters.
For the first $251$ coefficients we add the weighted channels \emph{before} taking absolute values (Section~\ref{sec:head}).
A rotation identity determines the total Hermite energy at each degree, so more than half of the required energies can be bounded by subtraction.
For the remaining coefficients we can afford to bound each channel separately, using analytic continuation and Parseval's identity (Section~\ref{sec:tails}).

\subsection{Relation to earlier work}\label{sec:prior}
Naor and Regev~\cite{NR14} showed that Krivine-type schemes approximate $\KGR$ arbitrarily well.
For recent progress on the real constant see~\cite{Hei26,LSX26,SLX26,Hei26b,JM26}.
Heilman, Jones, and Malavolta~\cite{HJM26b} proved $1.773\le\KGR\le1.7799$.

In the complex case we build on three ideas of Heilman, Jones, and Malavolta~\cite{HJM26}.
First, we mix kernels, as in the real case~\cite{BMMN11,NR14,LSX26,SLX26}.
Second, a realizable kernel with linear part $a\zeta$ and remainder of $\ell^1$ norm $\delta$ gives a slope of $a-\delta$.
They use a local inverse~\cite[Lemma~3.6]{HJM26}, whereas Lemma~\ref{lem:transfer} below uses tensor powers.
Third, they expand rounding maps in the Laguerre basis $z\,L_k^{(1)}(|z|^2)/\sqrt{k+1}$.
We use its two-variable counterpart to design the reflected pair.
The two underlying cell maps are trigonometric polynomials on radial cells, with a sum-of-squares certificate on each cell.
As in~\cite{HJM26}, we combine interval arithmetic for a finite set of coefficients with an analytic bound for the tail.

\subsection{Formal verification}
The ancillary Lean~4 package proves Theorem~\ref{thm:main} without hypotheses.
It also verifies the slope and the alternating sum of the mixture, the limits on phase and reflected channels, and the approximation by unimodular maps.
Section~\ref{sec:computations} states the eight finite computations.
Appendix~\ref{app:comp} explains the algorithms, and Appendix~\ref{app:lean} connects the arguments to the Lean declarations.
The package builds independently of the larger development~\cite{Gal26}.

\section{Preliminaries}\label{sec:prelim}

\subsection{Conventions}
Inner products are conjugate-linear in the first argument, so $\langle u,v\rangle=\sum_i\overline{u_i}v_i$ on $\C^N$.
We write $\D$ for the open unit disk, $\overline{\D}$ for its closure and $\T$ for the unit circle.
For $P=\sum_j\varpi_j X^j$ with real coefficients put $[X^j]P=\varpi_j$ and $\lone{P}=\sum_j|\varpi_j|$.
This norm is submultiplicative and bounds $|P(x)|$ for $|x|\le1$.

\subsection{Complex Gaussian variables}
The standard complex Gaussian measure on $\C$ is $\gC(dz) = \pi^{-1} e^{-|z|^2}\,dA(z)$; if $x_1,x_2$ are independent real standard Gaussians, then $(x_1+\ii x_2)/\sqrt2$ has law $\gC$. In polar coordinates,
\begin{equation}\label{eq:polar}
  \int_\C f\,d\gC \;=\; \int_0^\infty\!\!\int_0^{2\pi} f\bigl(\sqrt{s}\,e^{\ii\theta}\bigr)\,\frac{d\theta}{2\pi}\;e^{-s}\,ds ,
\end{equation}
and $\gC$ is invariant under $z\mapsto cz$, $|c|=1$. We write $\gCC=\gC\otimes\gC$.

\begin{definition}\label{def:pair}
For $\rho\in\overline{\D}$, let $\mathcal{N}_\rho$ be the law on $\C^2$ of $(X,Y) = \bigl(X,\ \rho X+\sqrt{1-|\rho|^2}\,X'\bigr)$, where $X$ and $X'$ are independent standard complex Gaussians. A pair with law $\mathcal{N}_\rho$ is a \emph{Gaussian pair with correlation $\rho$}.
\end{definition}

Then $\E[\overline X Y]=\rho$ and $\E[XY]=\E[X^2]=\E[Y^2]=0$.
The complex Gaussian vectors $\xi$ used here are complex-linear images of independent standard complex Gaussians.
Consequently $\E[\xi_i]=0$ and $\E[\xi_i\xi_j]=0$ for all $i,j$.
Together with these identities, the entries $\E[\overline{\xi_i}\xi_j]$ determine all covariances of real and imaginary parts, hence the joint law.
In particular $\E[\overline{\xi_i}\xi_j]=0$ implies independence of the two components.

\begin{lemma}\label{lem:expmoment}
If $X\sim\gC$ and $a,b$ are nonnegative integers, then
$\E[X^a\overline X^{\,b}]=\delta_{a,b}\,a!$.
\end{lemma}

\begin{proof}
Rotation invariance gives zero unless $a=b$. In that case $|X|^2$ has the exponential distribution of mean one, whose $a$th moment is $a!$.
\end{proof}

\subsection{Complex Hermite polynomials}\label{sec:hermite}
Introduce two independent parameters $\lambda,\lambda'$ and define the Wick monomials by
\begin{equation}\label{eq:genfn}
  \mathcal G_{\lambda,\lambda'}(z)
  :=\exp(\lambda z+\lambda'\bar z-\lambda\lambda')
  =\sum_{a,b\ge0}\frac{\lambda^a(\lambda')^b}{a!\,b!}\,\wick{z^a\bar z^{\,b}} .
\end{equation}
Expanding the exponentials gives
\[
  \wick{z^a\bar z^{\,b}}=\sum_{j=0}^{\min(a,b)}(-1)^j j!\binom{a}{j}\binom{b}{j}z^{a-j}\bar z^{\,b-j},
\]
and the \emph{complex Hermite polynomial} is $\mathcal{H}_{a,b}:=\wick{z^a\bar z^{\,b}}/\sqrt{a!\,b!}$. Thus $\mathcal{H}_{a,b}(cz)=c^{\,a-b}\mathcal{H}_{a,b}(z)$ for $|c|=1$; the integer $a-b$ is the \emph{charge}. Comparing~\eqref{eq:genfn} with $L_n^{(\alpha)}(s)=\sum_{i=0}^n(-1)^i\binom{n+\alpha}{n-i}\frac{s^i}{i!}$~\cite[Section~5.1]{Sze75} gives, for $z=\sqrt{s}\,e^{\ii\theta}$, $n=\min(a,b)$ and $\alpha=|a-b|$,
\begin{equation}\label{eq:hermite-polar}
  \mathcal{H}_{a,b}(z) \;=\; (-1)^n\, \phi_{n,\alpha}(s)\, e^{\ii(a-b)\theta},
  \qquad
  \phi_{n,\alpha}(s) \;:=\; \sqrt{\frac{n!}{(n+\alpha)!}}\; s^{\alpha/2}\, L_n^{(\alpha)}(s).
\end{equation}
In particular $\mathcal{H}_{k+1,k}(z) = (-1)^k z\,L_k^{(1)}(|z|^2)/\sqrt{k+1}$; up to signs this is the basis of~\cite{HJM26}.

\begin{lemma}[Mehler's formula]\label{lem:mehler}
Let $(X,Y)\sim\mathcal{N}_\rho$ with $\rho\in\overline{\D}$. Then for all $a,b,a',b'\ge0$,
\begin{equation}\label{eq:mehler}
  \E\big[\overline{\mathcal{H}_{a,b}(X)}\,\mathcal{H}_{a',b'}(Y)\big] \;=\; \delta_{a,a'}\,\delta_{b,b'}\;\rho^{a}\,\overline{\rho}^{\,b},
\end{equation}
and $\{\mathcal{H}_{a,b}\}_{a,b\ge0}$ is an orthonormal basis of $L^2(\C,\gC)$.
\end{lemma}

\begin{proof}
Use four real indeterminates $\lambda,\lambda',\nu,\nu'$ and take expectations coefficient by coefficient.
Conjugation acts only on the coefficients.
By Lemma~\ref{lem:expmoment}, the formal identity $\E\exp(uX+v\overline X)=\exp(uv)$ holds in the variables $u,v$.
Apply this identity to the two independent Gaussians in $Y=\rho X+\sqrt{1-|\rho|^2}\,X'$.
The terms involving only one of the two parameter pairs cancel, leaving
\[
  \E\bigl[\overline{\mathcal G_{\lambda,\lambda'}(X)}\,
             \mathcal G_{\nu,\nu'}(Y)\bigr]
   =\exp(\rho\,\lambda\nu+\overline\rho\,\lambda'\nu').
\]
Comparing coefficients gives~\eqref{eq:mehler}. Taking $\rho=1$ gives orthonormality.

For completeness, the leading term of each Wick monomial is $z^a\bar z^{\,b}$, so their span contains every polynomial in $z,\bar z$.
If $f\in L^2(\gC)$ is orthogonal to these polynomials, the finite measure $\overline f\,\gC$ has all moments zero.
Since $\int |f(z)|e^{R|z|}\,d\gC(z)<\infty$ for every $R>0$ by Cauchy--Schwarz, we can expand the Fourier exponential under the integral.
The Fourier transform of the measure vanishes, and uniqueness gives $f=0$ almost everywhere.
\end{proof}

On $\C^2$ we take products.
For a multi-index $\mathbf a=(a_1,b_1,a_2,b_2)$ set
\[
 \mathcal H_{\mathbf a}(z_1,z_2)=\mathcal H_{a_1,b_1}(z_1)\mathcal H_{a_2,b_2}(z_2),
 \qquad
 \widehat G(\mathbf a)=\langle\mathcal H_{\mathbf a},G\rangle_{L^2(\gCC)} .
\]
By Lemma~\ref{lem:mehler} and Fubini, the products are orthonormal in $L^2(\gCC)$. Their span contains all polynomials in the two coordinates and their conjugates, so the same Fourier argument in $\R^4$ proves completeness.
The coordinate degrees are $d_j(\mathbf a)=a_j+b_j$ and the total charge is
$\operatorname{ch}(\mathbf a)=a_1-b_1+a_2-b_2$.
We write $\wick{z^{\mathbf a}}=\sqrt{\mathbf a!}\,\mathcal H_{\mathbf a}$ with $\mathbf a!:=a_1!\,b_1!\,a_2!\,b_2!$.

\begin{definition}\label{def:charge}
A function $G:\C^2\to\C$ has \emph{charge one} if $G(cz_1,cz_2)=c\,G(z_1,z_2)$ for all $(z_1,z_2)\in\C^2$ and $c\in\T$.
\end{definition}

\begin{lemma}\label{lem:charge}
If $G\in L^2(\gCC)$ has charge one, then $\widehat{G}(\mathbf{a})=0$ for every multi-index with $\operatorname{ch}(\mathbf{a})\ne1$.
\end{lemma}

\begin{proof}
By invariance of $\gCC$, $\widehat{G}(\mathbf{a})=c^{\,1-\operatorname{ch}(\mathbf{a})}\,\widehat{G}(\mathbf{a})$ for all $c\in\T$.
\end{proof}

\begin{lemma}[Correlation of two functions]\label{lem:mehler2}
Let $\rho_1,\rho_2\in\overline{\D}$, let $(X_1,Y_1)\sim\mathcal{N}_{\rho_1}$ and $(X_2,Y_2)\sim\mathcal{N}_{\rho_2}$ be independent, and put $X=(X_1,X_2)$, $Y=(Y_1,Y_2)$. Then for all $F,G\in L^2(\gCC)$, with an absolutely convergent series,
\[
  \E\bigl[\overline{F(X)}\,G(Y)\bigr] \;=\; \sum_{\mathbf{a}}\overline{\widehat{F}(\mathbf{a})}\;\widehat{G}(\mathbf{a})\;\rho_1^{a_1}\,\overline{\rho_1}^{\,b_1}\,\rho_2^{a_2}\,\overline{\rho_2}^{\,b_2}.
\]
\end{lemma}

\begin{proof}
$F\mapsto F(X)$ and $G\mapsto G(Y)$ are isometries; expand $F$ and $G$ in the basis and use Lemma~\ref{lem:mehler} in each coordinate. Absolute convergence follows from the Cauchy--Schwarz inequality.
\end{proof}

\begin{definition}\label{def:theta}
For $G\in L^2(\gCC)$ and $\rho_1,\rho_2\in\overline{\D}$, the \emph{correlation function} of $G$ is $\Theta_G(\rho_1,\rho_2):=\E[\overline{G(X)}\,G(Y)]$, with $X,Y$ as in Lemma~\ref{lem:mehler2}.
\end{definition}

\section{General theory}\label{sec:theory}

\subsection{The transfer lemma}
\begin{definition}\label{def:dominated}
An absolutely summable real sequence $h = (h_k)_{k \ge 0}$ is \emph{dominated} if for all $m,n,N\ge1$, every $A \in \C^{m \times n}$ and all unit vectors $u_1,\dots,u_m, v_1,\dots,v_n \in \C^N$, with $\zeta_{rs}:=\langle u_r,v_s\rangle$,
\begin{equation}\label{eq:dominated}
  \Bigl| \sum_{k=0}^\infty h_k \sum_{r=1}^m \sum_{s=1}^n A_{rs}\, \zeta_{rs}\, |\zeta_{rs}|^{2k} \Bigr|
  \;\le\; C(A).
\end{equation}
We write $\Scl$ for the set of dominated sequences, and for $h\in\ell^1$ we put $D(h) := h_0 - \sum_{k=1}^\infty |h_k|$.
\end{definition}

\begin{lemma}[Transfer]\label{lem:transfer}
The set $\Scl$ is convex. If $h\in\Scl$ and $D(h) > 0$, then $\KGC \le 1 / D(h)$.
\end{lemma}

\begin{proof}
Convexity follows from the triangle inequality in~\eqref{eq:dominated}. Fix $A$ and unit vectors $u_r, v_s \in \C^N$. For $k \ge 0$ and $x \in \C^N$ let $\Psi_k(x) := x^{\otimes (k+1)} \otimes \overline{x}^{\,\otimes k} \in \C^{N^{2k+1}}$, with $\overline{x}$ the coordinatewise conjugate. Inner products are multiplicative under tensor products, so $\Psi_k$ maps unit vectors to unit vectors and
\begin{equation}\label{eq:tensor-power}
  \langle \Psi_k(u_r), \Psi_k(v_s) \rangle
  \;=\; \langle u_r, v_s \rangle^{k+1}\; \overline{\langle u_r, v_s \rangle}^{\,k}
  \;=\; \zeta_{rs}\,|\zeta_{rs}|^{2k}.
\end{equation}
Consequently $S_k=\sum_{r,s}A_{rs}\zeta_{rs}|\zeta_{rs}|^{2k}$ satisfies $|S_k|\le V(A)$ for every $k$.
Isolating the linear term in~\eqref{eq:dominated} gives
\[
  h_0|S_0|\le \Bigl|\sum_k h_k S_k\Bigr|+\sum_{k\ge1}|h_k||S_k|
       \le C(A)+V(A)\sum_{k\ge1}|h_k| .
\]
Since $D(h)>0$ implies $h_0>0$, taking the supremum over $N$ and the unit vectors gives $D(h)V(A)\le C(A)$.
\end{proof}

\subsection{The alternating ceiling}
For a real sequence $h\in\ell^1$, consider two functions on $\overline{\D}$,
\[
 K_h(\zeta)=\sum_{k\ge0} h_k\,\zeta|\zeta|^{2k},
 \qquad f_h(t)=\sum_{k\ge0} h_k\,t^{2k+1}.
\]
The kernel $K_h$ is the one in~\eqref{eq:dominated}.
Its restriction to the real interval $[-1,1]$ agrees with $f_h$, which is holomorphic in $\D$ and continuous on $\overline{\D}$.
As in the example of phase rounding, $K_h(\ii)=\ii\sum_k h_k$, whereas
\[
   f_h(\ii)=\ii W(h),\qquad W(h):=\sum_{k\ge0}(-1)^k h_k .
\]
We call $W(h)$ the \emph{alternating sum}.

\begin{proposition}[Alternating ceiling]\label{prop:nogo}
For every absolutely summable real sequence $h$ one has $D(h) \le W(h)$. Consequently, if $h^{(1)}, \dots, h^{(M)} \in \ell^1$ satisfy $W(h^{(i)}) \le \gamma$ for all $i$ and some $\gamma\in\R$, then every convex combination $H = \sum_{i=1}^M w_i h^{(i)}$ satisfies $D(H) \le \gamma$.
\end{proposition}

\begin{proof}
Subtracting the slope from the alternating sum gives the identity
\[
  W(h)-D(h)=2\sum_{k\ge1}\max\{0,(-1)^kh_k\}.
\]
Hence $D(h)\le W(h)$, and the assertion about mixtures follows by linearity of $W$.
\end{proof}

This identity tells us which coefficients need to cancel. A positive coefficient of even index $k\ge2$ or a negative coefficient of odd index costs twice its magnitude in the gap $W-D$.

\subsection{Gaussian realization of a channel}\label{sec:realization}

\begin{lemma}[Polynomial lift]\label{lem:lift}
Let $P$ be a real polynomial with $\lone{P}\le1$. For every $N\ge1$ there are $N'\ge1$ and maps $\mathcal{L}_P,\mathcal{R}_P$ from the unit sphere of $\C^N$ to the unit sphere of $\C^{N'}$ such that $\langle \mathcal{L}_P(u),\mathcal{R}_P(v)\rangle = \zeta\,P(|\zeta|^2)$ for all unit vectors $u,v$, with $\zeta=\langle u,v\rangle$.
\end{lemma}

\begin{proof}
Write $P=\sum_{j=0}^d\varpi_j X^j$ and $\varepsilon=\sqrt{1-\lone P}$.
Use one mutually orthogonal summand for each tensor power from~\eqref{eq:tensor-power}, and two additional coordinates,
\[
 \begin{aligned}
 \mathcal L_P(u)&=\Bigl(\bigoplus_{j=0}^d\sqrt{|\varpi_j|}\,\Psi_j(u)\Bigr)\oplus(0,\varepsilon),\\
 \mathcal R_P(v)&=\Bigl(\bigoplus_{j=0}^d\operatorname{sgn}(\varpi_j)\sqrt{|\varpi_j|}\,\Psi_j(v)\Bigr)\oplus(\varepsilon,0).
 \end{aligned}
\]
The last two coordinates complete both squared norms to one without changing the inner product.
The remaining summands contribute $\sum_j\varpi_j\zeta|\zeta|^{2j}$.
\end{proof}

\begin{lemma}[Gaussian projection]\label{lem:proj}
Let $g=(g_1,\dots,g_{N})$ be a vector of independent standard complex Gaussians and put $X_a:=\sum_{i}\overline{g_i}\,a_i$ for $a\in\C^{N}$. If $a,b\in\C^N$ are unit vectors, then $(X_a,X_b)$ is a Gaussian pair with correlation $\langle a,b\rangle$.
\end{lemma}

\begin{proof}
The conjugates $\overline{g_i}$ are again independent standard complex Gaussians.
Thus $(X_a,X_b)$ is a complex Gaussian vector with standard marginals and
$\E[\overline{X_a}X_b]=\sum_i\overline{a_i}b_i=\langle a,b\rangle$.
These covariances determine the law, including when $|\langle a,b\rangle|=1$.
\end{proof}

\begin{definition}\label{def:energy}
Let $G\in L^2(\gCC)$ have charge one. For integers $d_1,d_2\ge0$ the \emph{energy} of $G$ in bidegree $(d_1,d_2)$ is
\[
  E_G(d_1, d_2) \;:=\; \sum_{\mathbf{a}:\ d_1(\mathbf{a})=d_1,\ d_2(\mathbf{a})=d_2,\ \operatorname{ch}(\mathbf{a})=1}
  \bigl|\widehat{G}(\mathbf{a})\bigr|^2 .
\]
\end{definition}

Since $\operatorname{ch}(\mathbf{a})\equiv d_1(\mathbf{a})+d_2(\mathbf{a})\pmod 2$, the energy vanishes unless $d_1+d_2$ is odd, and $\sum_{d_1,d_2}E_G(d_1,d_2)=\|G\|_{L^2(\gCC)}^2$ by Lemma~\ref{lem:charge}.

\begin{proposition}[Channel series]\label{prop:channel}
Let $G:\C^2\to\overline{\D}$ be measurable of charge one, and let $P,Q$ be real polynomials with $\lone{P}\le1$ and $\lone{Q}\le1$. Define
\begin{equation}\label{eq:bivar-kernel}
  h_k \;:=\; \sum_{d_1 + d_2 \text{ odd}} E_G(d_1, d_2) \; [X^k]\!\left(X^{(d_1+d_2-1)/2}\, P(X)^{d_1}\, Q(X)^{d_2}\right),\qquad k\ge0 .
\end{equation}
We call $h$ the \emph{channel series} of $(G,P,Q)$. It satisfies the following properties.
\begin{enumerate}
\item $\sum_{k\ge0}|h_k|\le\|G\|_{L^2(\gCC)}^2\le1$.
\item $\Theta_G\bigl(\zeta P(|\zeta|^2),\,\zeta Q(|\zeta|^2)\bigr)=K_h(\zeta)$ for $\zeta\in\overline{\D}$.
\item $h\in\Scl$.
\end{enumerate}
\end{proposition}

\begin{proof}
Each bidegree contributes a polynomial of coefficient norm at most one times its energy.
Summing these norms and using Parseval gives (1).

For (2), put $x=|\zeta|^2$, $\rho_1=\zeta P(x)$ and $\rho_2=\zeta Q(x)$.
For a multi-index of charge one,
$b_1+b_2=(d_1+d_2-1)/2$ and $a_1+a_2=b_1+b_2+1$.
Since $P(x)$ and $Q(x)$ are real, its correlation factor in Lemma~\ref{lem:mehler2} is
\[
 \rho_1^{a_1}\overline{\rho_1}^{\,b_1}\rho_2^{a_2}\overline{\rho_2}^{\,b_2}
    =\zeta\, x^{(d_1+d_2-1)/2}P(x)^{d_1}Q(x)^{d_2}.
\]
Grouping by bidegree and expanding the polynomials gives (2).
The norm estimate above justifies the rearrangement even on the unit circle.

For (3), we must realize all pairs of correlations at once.
Take unit vectors $u_r,v_s$ and two independent standard complex Gaussian vectors $g,g'$ in the spaces of the lifts for $P,Q$, respectively.
Using Lemma~\ref{lem:proj}, put
\[
 \begin{aligned}
  \mathbf X_r&=\bigl(X_{\mathcal L_P(u_r)}(g),X_{\mathcal L_Q(u_r)}(g')\bigr),\\
  \mathbf Y_s&=\bigl(X_{\mathcal R_P(v_s)}(g),X_{\mathcal R_Q(v_s)}(g')\bigr).
 \end{aligned}
\]
The same $g,g'$ serve every row and column.
For each $(r,s)$, Lemmas~\ref{lem:lift} and~\ref{lem:proj} give the two independent Gaussian pairs in (2) with $\zeta=\zeta_{rs}$.
Thus $Z_r=G(\mathbf X_r)$ and $Z'_s=G(\mathbf Y_s)$ have $\E[\overline{Z_r}Z'_s]=K_h(\zeta_{rs})$.
Since both scalars have modulus at most one,
\[
  \Bigl|\sum_{k=0}^\infty h_k\sum_{r,s} A_{rs}\,\zeta_{rs}|\zeta_{rs}|^{2k}\Bigr|
  \;\le\; \E\,\Bigl|\sum_{r,s} A_{rs} \, \overline{Z_r}\, Z'_s\Bigr|
  \;\le\; C(A). \qedhere
\]
\end{proof}

By Lemma~\ref{lem:transfer}, a convex combination $H=\sum_pw_ph^{(p)}$ of channel series with $D(H)>0$ gives $\KGC\le1/D(H)$; probabilistically, one channel is chosen at random with probabilities $w_p$.

\subsection{Phase channels}\label{sec:phase}
The basic example is the phase map $G(z_1,z_2)=\ph(z_1)$.

\begin{lemma}\label{lem:phase-energy}
For $G(z_1,z_2)=\ph(z_1)$ one has $E_G(2k+1,0)=r_k$ for $k\ge0$, with $r_k$ as in~\eqref{eq:phi-haagerup}, and $E_G(d_1,d_2)=0$ otherwise. Consequently the channel series of $(G,P,Q)$ does not depend on $Q$ and is
\begin{equation}\label{eq:phase-series}
  h_k \;=\; \sum_{m=0}^k r_m\, [X^{k-m}]\, P(X)^{2m+1}.
\end{equation}
\end{lemma}

\begin{proof}
Since $G$ depends only on $z_1$, integrating in $z_2$ gives the factor $\langle\mathcal H_{a_2,b_2},1\rangle$.
By Lemma~\ref{lem:mehler} this vanishes unless $a_2=b_2=0$, since $\mathcal H_{0,0}=1$.
Lemma~\ref{lem:charge} then gives $a_1-b_1=1$.
By~\eqref{eq:polar} and~\eqref{eq:hermite-polar},
\[
  \widehat G(k+1,k,0,0)=\frac{(-1)^k}{\sqrt{k+1}}
       \int_0^\infty s^{1/2}L_k^{(1)}(s)e^{-s}\,ds .
\]
To evaluate the integrals, multiply the generating function for $L_k^{(1)}$~\cite[Section~5.1]{Sze75} by $s^{1/2}e^{-s}$ and integrate.
For $|x|<1/2$ this gives
\[
 \sum_{k\ge0}x^k\int_0^\infty s^{1/2}L_k^{(1)}(s)e^{-s}\,ds
  =\frac{1}{(1-x)^2}\int_0^\infty s^{1/2}e^{-s/(1-x)}\,ds
  =\frac{\sqrt\pi}{2\sqrt{1-x}} .
\]
Indeed $|L_k^{(1)}(s)|\le L_k^{(1)}(-s)$ yields an integrable majorant for the absolute sum.
Comparing coefficients gives the integral $\frac{\sqrt\pi}{2}\binom{2k}{k}4^{-k}$.
Squaring the normalized coefficient gives $r_k$, and~\eqref{eq:bivar-kernel} gives~\eqref{eq:phase-series}.
\end{proof}

For $P=1$ this recovers~\eqref{eq:phi-haagerup}.

\begin{proposition}[Ceiling for phase channels]\label{prop:phase-ceiling}
Let $P$ be a real polynomial with $\lone{P}\le1$ and let $h$ be the series~\eqref{eq:phase-series}. Then $|W(h)|\le\gd$. Consequently every convex combination $H$ of such series satisfies $D(H)\le\gd$.
\end{proposition}

\begin{proof}
Put $\tau=P(-1)$. Then $|\tau|\le1$.
Summing~\eqref{eq:phase-series} with alternating signs is legitimate since $\sum_m r_m\lone{P}^{2m+1}\le1$.
We obtain
\[
 W(h)=\sum_{m\ge0}(-1)^m r_m\tau^{2m+1}
     =\int_0^{\pi/2}\frac{\tau\cos^2t}{\sqrt{1+\tau^2\sin^2t}}\,dt .
\]
Here is a direct proof of the integral identity, including the endpoints.
Put $b_m=4^{-m}\binom{2m}{m}$ and $S_n(x)=\sum_{m=0}^n(-1)^m b_m x^m$.
The recurrence for $b_m$ cancels all but the last term in the derivative
\[
  \frac{d}{dx}\bigl(\sqrt{1+x}\,S_n(x)\bigr)
   =\frac{(-1)^n(2n+1)b_n x^n}{2\sqrt{1+x}} .
\]
Thus for $x\ge0$ the even partial sums bound $(1+x)^{-1/2}$ from above and the odd ones from below.
Substitute $x=\tau^2\sin^2t$, multiply by $\cos^2t$ and integrate.
Since $\int_0^{\pi/2}\cos^2t\,\sin^{2m}t\,dt=\pi b_m/(4(m+1))$, the two bounds converge to the same sum because $\sum_m r_m=\|\ph\|_{L^2(\gC)}^2=1$ by Lemma~\ref{lem:phase-energy} and Parseval's identity.
Multiplication by $\tau$ proves the identity.
For $|\tau|\le1$,
\[
 \frac{|\tau|}{\sqrt{1+\tau^2\sin^2t}}\le\frac{1}{\sqrt{1+\sin^2t}},
\]
since squaring and clearing denominators leaves just $\tau^2\le1$.
Integration gives $|W(h)|\le\gd$. Now apply Proposition~\ref{prop:nogo}.
\end{proof}

So a mixture can only reach a slope above $\gd$ if it contains a channel with $W>\gd$, and such a channel is not a phase channel. The next section constructs one.

\section{The construction}\label{sec:construction}

\subsection{Cell maps}\label{sec:cellmaps}
Divide $[0,6)$ into the $64$ intervals $I_i := [\frac{3i}{32}, \frac{3(i+1)}{32})$, $0 \le i < 64$.

\begin{definition}[Cell map]\label{def:cellmap}
A \emph{cell table} is a family of integers $c^{\mathrm{re}}_{\ell,i,j}, c^{\mathrm{im}}_{\ell,i,j}$, $0 \le \ell < 36$, $0\le i,j<64$; put $c_{\ell,i,j}:=c^{\mathrm{re}}_{\ell,i,j} + \ii\, c^{\mathrm{im}}_{\ell,i,j}$. Its \emph{cell map} $F:\C^2\to\C$ is $F(z_1, z_2) := 0$ if $z_1 = 0$, $z_2 = 0$, $|z_1| \ge 6$, or $|z_2| \ge 6$, and otherwise, if $(|z_1|, |z_2|) \in I_i \times I_j$,
\begin{equation}\label{eq:cell-fn}
  F(z_1, z_2) \;:=\; \ph(z_2)\, \overline{\mathsf{u}}^{\,17}\, \sum_{\ell=0}^{35} \frac{c_{\ell,i,j}}{2^{24}}\, \mathsf{u}^\ell,
  \qquad \mathsf{u} \;:=\; \ph(z_1)\,\overline{\ph(z_2)} \;\in\; \T .
\end{equation}
\end{definition}

For $z_1z_2\ne0$, write $z_r=|z_r|e^{\ii\theta_r}$. On the cell $I_i\times I_j$ we have
\begin{equation}\label{eq:cell-fourier}
  F(z_1,z_2)\;=\;\sum_{m=-17}^{18}\frac{c_{m+17,i,j}}{2^{24}}\;e^{\ii m\theta_1+\ii(1-m)\theta_2} .
\end{equation}

\begin{lemma}\label{lem:cell-basic}
Every cell map is Borel measurable, bounded, and of charge one.
\end{lemma}

\begin{proof}
Measurability and boundedness are clear; $(z_1,z_2)\mapsto(cz_1,cz_2)$ fixes the moduli and $\mathsf{u}$ and multiplies $\ph(z_2)$ by $c$.
\end{proof}

\begin{lemma}[Sum-of-squares bound]\label{lem:sos}
Let $F$ be the cell map of a cell table $(c_{\ell,i,j})$ and let $(s_{\ell,i,j})$ be a second cell table. For a cell $(i,j)$ put
\[
  \kappa_m \;:=\; \sum_{d=0}^{35-m} \bigl(c_{d+m,i,j}\,\overline{c_{d,i,j}} + s_{d+m,i,j}\,\overline{s_{d,i,j}}\bigr)\qquad(0\le m\le35).
\]
If, for every cell $(i,j)$,
\begin{equation}\label{eq:sos-cond}
  \kappa_0 + 2 \sum_{m=1}^{35} \big(|\RePart \kappa_m| + |\ImPart \kappa_m|\big) \;\le\; 2^{48},
\end{equation}
then $|F(z_1, z_2)| \le 1$ for all $(z_1,z_2)\in\C^2$.
\end{lemma}

\begin{proof}
With $C_{i,j}(\mathsf{u}) := \sum_{\ell} c_{\ell,i,j}\, \mathsf{u}^\ell$ and $S_{i,j}(\mathsf{u}) := \sum_{\ell} s_{\ell,i,j}\, \mathsf{u}^\ell$, for $|\mathsf{u}|=1$ we have $|C_{i,j}(\mathsf{u})|^2 + |S_{i,j}(\mathsf{u})|^2 = \kappa_0+2\sum_{m\ge1}\RePart(\kappa_m\mathsf{u}^m)\le2^{48}$ by~\eqref{eq:sos-cond}, and $|F|=2^{-24}|C_{i,j}(\mathsf{u})|$ on the cell away from the axes. On the axes and outside the cells $F$ vanishes.
\end{proof}

When $|C_{i,j}|\le2^{24}$ on the unit circle, the Fej\'er--Riesz theorem factors $2^{48}-|C_{i,j}|^2$ as $|S|^2$.
Rounding the coefficients of $S$ to Gaussian integers gives a candidate witness.
Rounding may spoil the inequality. We accept a witness only after checking~\eqref{eq:sos-cond} in integers.

Put $s_i:=(3i/32)^2$ for $0\le i\le64$ and, with $\phi_{n,\alpha}$ as in~\eqref{eq:hermite-polar},
\begin{equation}\label{eq:J-def}
  J_{n,\alpha,i} \;:=\; \int_{s_i}^{s_{i+1}} \phi_{n,\alpha}(s)\, e^{-s}\,ds
  \qquad (n,\alpha\ge0,\ 0\le i<64).
\end{equation}

\begin{lemma}[Hermite coefficients of a cell map]\label{lem:cell-hermite}
Let $F$ be the cell map of the table $(c_{\ell,i,j})$, and let $\mathbf{a}=(a_1,b_1,a_2,b_2)$ be a multi-index of charge one. Put $m:=a_1-b_1$, $n_1:=\min(a_1,b_1)$ and $n_2:=\min(a_2,b_2)$. If $m\notin[-17,18]$, then $\widehat{F}(\mathbf{a})=0$. Otherwise
\[
  \widehat{F}(\mathbf{a}) \;=\; \frac{(-1)^{n_1+n_2}}{2^{24}}\ \sum_{i,j=0}^{63} c_{m+17,i,j}\; J_{n_1,|m|,i}\; J_{n_2,|1-m|,j} .
\]
\end{lemma}

\begin{proof}
Here $a_2-b_2=1-m$, so by~\eqref{eq:hermite-polar} $\overline{\mathcal{H}_{\mathbf{a}}}=(-1)^{n_1+n_2}\phi_{n_1,|m|}(|z_1|^2)\phi_{n_2,|1-m|}(|z_2|^2)e^{-\ii m\theta_1-\ii(1-m)\theta_2}$. Integrate against $F$ cell by cell with~\eqref{eq:polar}: the angular integral selects the term $m$ of~\eqref{eq:cell-fourier}, and the radial integrals are $J_{n_1,|m|,i}J_{n_2,|1-m|,j}$.
\end{proof}

The two cell tables of the certificate, each with a witness table, are in the ancillary files (Appendix~\ref{app:lean}); their entries are integers of absolute value less than $2^{25}$. We denote their cell maps by $\ftig$ and $\Tcell$ (the tables \texttt{tig} and \texttt{tcell} of the Lean package). By Lemmas~\ref{lem:cell-basic} and~\ref{lem:sos} and Computation~\ref{comp:sos}, both are Borel measurable maps $\C^2\to\overline{\D}$ of charge one.

\subsection{The reflected pair}\label{sec:tiger}
The channels with $W>\gd$ use the preprocessing $(P,Q)=(-R,R)$.

\begin{lemma}[Antisymmetric preprocessing]\label{lem:anti}
Let $G:\C^2\to\overline{\D}$ be measurable of charge one and let $R$ be a real polynomial with $\lone{R}\le1$. Then the channel series of $(G,-R,R)$ is
\begin{equation}\label{eq:anti-series}
  h_k \;=\; \sum_{n=0}^k \mu_n(G)\, [X^{k-n}]\, R(X)^{2n+1},
  \qquad
  \mu_n(G) \;:=\; \sum_{d_1 + d_2 = 2n + 1} (-1)^{d_1} E_{G}(d_1, d_2).
\end{equation}
\end{lemma}

\begin{proof}
In~\eqref{eq:bivar-kernel}, for $d_1+d_2=2n+1$ the polynomial is $(-1)^{d_1}X^nR^{2n+1}$.
\end{proof}

We call $\mu_n(G)$ the \emph{overlaps} of $G$.
To see the reflection, take two independent pairs $(X_j,Y_j)$ of common correlation $\rho$.
Then $(-X_1,Y_1)$ has correlation $-\rho$, so
\[
 \Theta_G(-\rho,\rho)=\E[\overline{G^-(X)}\,G(Y)],
 \qquad G^-(z_1,z_2)=G(-z_1,z_2).
\]
Thus for $\rho=\zeta R(|\zeta|^2)$ we may use the same preprocessor $R$ in both coordinates, rounding the rows with $G^-$ and the columns with $G$.

\begin{proposition}[Overlaps of a cell map]\label{prop:mu}
Let $F$ be the cell map of the table $(c_{\ell,i,j})$ and assume $|F|\le1$. For $m\in\Z$ put $k_0(m) := (|m| + |1-m| - 1)/2$. Then for every $n\ge0$,
\begin{equation}\label{eq:mu-tiger}
  \mu_n(F) \;=\; \sum_{m = -17}^{18} (-1)^m \sum_{\substack{n_1,n_2\ge0\\ n_1 + n_2 = n-k_0(m)}}
  \ \Bigl|\,\sum_{i,j=0}^{63} \frac{c_{m+17,i,j}}{2^{24}}\, J_{n_1,|m|,i}\, J_{n_2,|1-m|,j}\Bigr|^2 .
\end{equation}
\end{proposition}

\begin{proof}
Multi-indices of charge one correspond to triples $(m,n_1,n_2)$, with $d_1=2n_1+|m|$ and $d_2=2n_2+|1-m|$; so $d_1+d_2=2(n_1+n_2+k_0(m))+1$ and $(-1)^{d_1}=(-1)^m$. Insert Lemma~\ref{lem:cell-hermite}.
\end{proof}

\subsection{The smoothed map}\label{sec:smooth}
For the remaining non-phase channels we rotate the inputs of $\Tcell$ and average over noise in one coordinate.
This attenuates high degrees in that coordinate while preserving the charge.
Fix
\begin{equation}\label{eq:smooth-params}
  (c_\theta, s_\theta) \;:=\; \left(\frac{23187}{24245},\, \frac{7084}{24245}\right),
  \qquad
  (s_\eta, c_\eta) \;:=\; \left(\frac{87841}{98209},\, \frac{43920}{98209}\right),
\end{equation}
which satisfy $c_\theta^2 + s_\theta^2 = 1$ and $s_\eta^2 + c_\eta^2 = 1$, and define
\begin{equation}\label{eq:smooth-map}
  \fsm(z_1, z_2) \;:=\; \int_{\C} \Tcell\!\Big(c_\theta z_1 + s_\theta z_2,\; s_\eta(-s_\theta z_1 + c_\theta z_2) + c_\eta\, \xi\Big)\, d\gC(\xi).
\end{equation}

\begin{lemma}\label{lem:smooth-basic}
The map $\fsm$ is Borel measurable, satisfies $|\fsm|\le1$ on $\C^2$, and has charge one.
\end{lemma}

\begin{proof}
Integrating the bounded Borel function in~\eqref{eq:smooth-map} gives a Borel map of modulus at most one.
For $c\in\T$, substitute $\xi=c\xi'$ in the formula for $\fsm(cz_1,cz_2)$.
The measure is invariant and $\Tcell$ has charge one, so the result is $c\fsm(z_1,z_2)$.
\end{proof}

For integers $a_1,a_2\ge0$ and $0\le k\le a_1+a_2$ let
\begin{equation}\label{eq:beta-def}
  \chi(a_1,a_2;k)\;:=\;\bigl[x^k\,y^{\,a_1+a_2-k}\bigr]\ \bigl(c_\theta\,x-s_\eta s_\theta\,y\bigr)^{a_1}\,\bigl(s_\theta\,x+s_\eta c_\theta\,y\bigr)^{a_2},
\end{equation}
a rational number.

\begin{lemma}[Hermite coefficients of the smoothed map]\label{lem:smooth-hermite}
For every multi-index $\mathbf{a}=(a_1,b_1,a_2,b_2)$,
\[
  \bigl\langle \wick{z^{\mathbf{a}}},\,\fsm\bigr\rangle_{L^2(\gCC)}
  \;=\;\sum_{k=0}^{a_1+a_2}\ \sum_{l=0}^{b_1+b_2}\chi(a_1,a_2;k)\,\chi(b_1,b_2;l)\;
  \bigl\langle \wick{z^{(k,\,l,\,a_1+a_2-k,\,b_1+b_2-l)}},\,\Tcell\bigr\rangle_{L^2(\gCC)} .
\]
\end{lemma}

\begin{proof}
Let $X\sim\gCC$ and $\xi\sim\gC$ be independent.
Make two real orthogonal changes of coordinates,
\[
 \begin{aligned}
   \Upsilon_1&=c_\theta X_1+s_\theta X_2,&
   \Upsilon_0&=-s_\theta X_1+c_\theta X_2,\\
   \Upsilon_2&=s_\eta \Upsilon_0+c_\eta\xi,&
   Z&=-c_\eta \Upsilon_0+s_\eta\xi .
 \end{aligned}
\]
Then $\Upsilon_1,\Upsilon_2,Z$ are independent standard complex Gaussians.
For $\Phi\in L^2(\gCC)$, conditioning on $X$ in~\eqref{eq:smooth-map} gives
\[
 \langle\Phi,\fsm\rangle=\E[\overline{\Phi(X)}\,\Tcell(\Upsilon_1,\Upsilon_2)].
\]

Apply this identity coefficient by coefficient to the product $\mathcal G_\lambda$ of the generating functions in~\eqref{eq:genfn}, with four real indeterminates $\lambda=(\lambda_1,\lambda_1',\lambda_2,\lambda_2')$.
Set
\[
 \nu_1=c_\theta\lambda_1+s_\theta\lambda_2,\qquad
 \nu_0=-s_\theta\lambda_1+c_\theta\lambda_2,\qquad
 \nu_2=s_\eta\nu_0
\]
and define the primed parameters in the same way.
Then $\lambda_1 X_1+\lambda_2 X_2=\nu_1\Upsilon_1+\nu_2\Upsilon_2-c_\eta\nu_0 Z$.
The corresponding identity holds for the conjugate variables with primed parameters.
In the exponential, the constant term is $-\nu_1\nu_1'-\nu_0\nu_0'$.
Integrating out $Z$ adds $c_\eta^2\nu_0\nu_0'$ by Lemma~\ref{lem:expmoment}, changing $-\nu_0\nu_0'$ into $-\nu_2\nu_2'$.
Thus for $\nu=(\nu_1,\nu_1',\nu_2,\nu_2')$ we obtain
\begin{equation}\label{eq:gen-smooth}
  \langle \mathcal{G}_\lambda,\fsm\rangle\;=\;\langle \mathcal{G}_\nu,\Tcell\rangle .
\end{equation}
Take formal derivatives of~\eqref{eq:gen-smooth} at zero.
By~\eqref{eq:genfn} the derivatives on the left give the Wick monomials, with the factorials canceled.
On the right the chain rule gives
\[
  \partial_{\lambda_1}=c_\theta\partial_{\nu_1}-s_\eta s_\theta\partial_{\nu_2},
  \qquad
  \partial_{\lambda_2}=s_\theta\partial_{\nu_1}+s_\eta c_\theta\partial_{\nu_2},
\]
and the same relations for the primed parameters.
The coefficient of $\partial_{\nu_1}^k\partial_{\nu_2}^{a_1+a_2-k}$ in
$\partial_{\lambda_1}^{a_1}\partial_{\lambda_2}^{a_2}$ is exactly $\chi(a_1,a_2;k)$.
The primed derivatives give the second factor.
\end{proof}

In the certificate the map $\fsm$ is always paired with $Q(X)=-X$.
This choice serves three purposes at once.
First, $Q(-1)=1$, so the alternating-sum signs in Remark~\ref{rem:W-tig} below match $(1,1)$.
Second, in $h_1=[X]P\,E_{\fsm}(1,0)+P(0)^3E_{\fsm}(3,0)-E_{\fsm}(0,1)$, the term $-E_{\fsm}(0,1)$ nearly cancels the map's own cubic contribution $P(0)^3E_{\fsm}(3,0)$; together with $[X]P<0$, this leaves a small negative $h_1$ that helps offset the reflected pair (Computation~\ref{comp:head}(c) and Remark~\ref{rem:cancel}).
Third, the factor $Q(X)^{d_2}=(-X)^{d_2}$ narrows the range for $h_k$ in~\eqref{eq:bivar-kernel} from $d_1+d_2\le 2k+1$ to $d_1+3d_2\le 2k+1$. Of the $21168$ bidegrees needed through $k=250$, Computation~\ref{comp:energies} bounds $10660$ by subtraction, giving a common upper bound of $2^{-38}$.

\begin{lemma}[Banded head]\label{lem:banded}
Let $G:\C^2\to\overline{\D}$ be measurable of charge one, and let $P$ be a real polynomial with $\lone{P}\le1$. Then the channel series of $(G,P,-X)$ is
\begin{equation}\label{eq:banded}
  h_k\;=\;\sum_{\substack{d_1+d_2\ \mathrm{odd}\\ d_1+3d_2\le 2k+1}}(-1)^{d_2}\,E_G(d_1,d_2)\ \bigl[X^{\,k-(d_1+3d_2-1)/2}\bigr]\,P(X)^{d_1}.
\end{equation}
In particular, $h_0,\dots,h_{250}$ depend only on the energies with $d_1+d_2$ odd and $d_1+3d_2\le501$; there are $21168$ such pairs $(d_1,d_2)$, and they satisfy $d_2\le167$.
\end{lemma}

\begin{proof}
For $Q=-X$ the polynomial in~\eqref{eq:bivar-kernel} is $(-1)^{d_2}X^{(d_1+3d_2-1)/2}P^{d_1}$.
\end{proof}

\begin{remark}[What reflection changes]\label{rem:W-tig}
For a fixed map $G$, the alternating sum depends on the preprocessing polynomials only through $\epsilon_1=P(-1)$ and $\epsilon_2=Q(-1)$.
Indeed, absolute convergence lets us evaluate~\eqref{eq:bivar-kernel} at $X=-1$, giving
\[
  W(h)=\sum_{n\ge0}\ \sum_{d_1+d_2=2n+1}(-1)^n\epsilon_1^{d_1}\epsilon_2^{d_2}E_G(d_1,d_2).
\]
Changing $(\epsilon_1,\epsilon_2)$ from $(1,1)$ to $(-1,1)$ reverses the sign precisely when $d_1$ is odd.
This makes the cubic components $z_1(|z_2|^2-1)$ and $z_1(|z_1|^2-2)$ contribute positively.
It costs the positive contribution of $z_1$ but leaves that of $z_2$ intact.

For $G=\ftig$ and $(P,Q)=(-R,R)$ with $R(-1)=1$ we obtain
\begin{equation}\label{eq:W-tig}
  0.712901<W(h)<0.7129015 .
\end{equation}
One calculation suffices for every such $R$.
Take channel~$4$ in Table~\ref{tab:cert}, use Computation~\ref{comp:head}(c) for its first $251$ terms and add the tail allowance $\tau_4$ from Proposition~\ref{prop:tails} on either side.
For $G=\fsm$ with $P(-1)=Q(-1)=1$, the same argument with channel~$0$ gives $W(h)<0.711921<\gd$.
The phase channel has $W(h)\le\gd$ by Proposition~\ref{prop:phase-ceiling}.
In Table~\ref{tab:cert}, $P_p(-1)=Q_p(-1)=1$ for $p=0,1,5$, and $R_p(-1)=1$ for $p=3,4$.
Thus precisely channels~$3$ and~$4$ have $W>\gd$.
\end{remark}

\section{The certificate}\label{sec:cert}

\subsection{The six channels}
The certificate consists of the two cell tables and their witnesses, together with the rational parameters in Table~\ref{tab:cert}.
Choose a single index $p$ with probability $w_p$ and use the same channel for every row and column.
The triples of Proposition~\ref{prop:channel} are
\begin{equation}\label{eq:six-channels}
  (G_p,P_p,Q_p)=\begin{cases}
    (\fsm,\ P_p,\ -X), & p\in\{0,1,5\},\\
    ((z_1,z_2)\mapsto\ph(z_1),\ P_2,\ 0), & p=2,\\
    (\ftig,\ -R_p,\ R_p), & p\in\{3,4\}.
  \end{cases}
\end{equation}
Thus the two reflected channels have $P_p=-R_p$ and $Q_p=R_p$.
Because~\eqref{eq:bivar-kernel} is nonlinear in $P_p$ and $R_p$, mixing distinct preprocessors on one map differs from using their average: for a reflected channel, Section~\ref{sec:why-mix} gives $h_1=[X]R\,\mu_0+R(0)^3\mu_1$ with $\mu_1>0$ and $0<R_4(0)<R_3(0)$, so strict convexity changes $h_1$ if $R_3,R_4$ are averaged first.
Let $h^{(p)}$ be the series of channel $p$ and $H_k=\sum_{p=0}^5 w_p h^{(p)}_k$.
The columns after the weights in Table~\ref{tab:cert} specify the tail estimates.
We continue $f_{h^{(p)}}$ to the disk of radius $r_{\mathrm{reg},p}$.
On the smaller circle of radius $\varrho_p>1$, a Gaussian estimate with parameter $\beta_p$ bounds its mean square by $B_p$.
This gives a bound $\tau_p$ for the absolute sum of coefficients beyond $k=250$.

The target for $H_0$ is $\ccert$.
We allow a total error $\eta_{\mathrm{cert}}$ for the distance to this target and the absolute values of $H_1,\ldots,H_{250}$.
Adding the weighted tail allowances gives $\dcert$. Explicitly,
\begin{equation}\label{eq:cert-consts}
  \ccert:=\frac{711974258589}{10^{12}},\;\;
  \eta_{\mathrm{cert}}:=\frac{6657850}{10^{12}},\;\;
  \dcert:=\eta_{\mathrm{cert}}+\sum_{p=0}^5w_p\tau_p=\frac{6705314847032059049}{10^{24}}.
\end{equation}

\begin{table}[htbp]
\centering
\caption{The six channels, with $\Delta=10^{12}$ and $\Delta_6=10^6$.}\label{tab:cert}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.32}
\begin{tabular}{@{}cllllll@{}}
\toprule
$p$ & Map $G_p$ & Weight $w_p$ & $(\varrho_p,\, r_{\mathrm{reg},p},\, \beta_p)$ & $B_p$ & $\tau_p$ & Polynomials \\
\midrule
$0$ & $\fsm$ & $\dfrac{855656321685}{\Delta}$ & $\Big(\dfrac{1037}{1000},\,\dfrac{1038}{1000},\,\dfrac{1}{4}\Big)$ & $\dfrac{2528814}{\Delta_6}$ & $\dfrac{50024}{\Delta}$ & $P_0 = \tfrac{991}{1000} - \tfrac{9}{1000}X,\; Q_0 = -X$ \\[7pt]
$1$ & $\fsm$ & $\dfrac{87304183672}{\Delta}$ & $\Big(\dfrac{1037}{1000},\,\dfrac{4153}{4000},\,\dfrac{1}{4}\Big)$ & $\dfrac{2507841}{\Delta_6}$ & $\dfrac{49816}{\Delta}$ & $P_1 = \tfrac{99}{100} - \tfrac{1}{100}X,\; Q_1 = -X$ \\[7pt]
$2$ & $\ph(z_1)$ & $\dfrac{156229336}{\Delta}$ & $\Big(\dfrac{103}{100},\,\dfrac{259}{250},\,\dfrac{1}{5}\Big)$ & $\dfrac{2919013}{\Delta_6}$ & $\dfrac{1785796}{\Delta}$ & $P_2(X)$ (degree $14$),\; $Q_2 = 0$ \\[7pt]
$3$ & $\ftig$ & $\dfrac{117021055}{\Delta}$ & $\Big(\dfrac{207}{200},\,\dfrac{259}{250},\,\dfrac{2}{5}\Big)$ & $\dfrac{1692090}{\Delta_6}$ & $\dfrac{110835}{\Delta}$ & $P_3 = -R_3(X),\; Q_3 = R_3(X)$ (degree $1$) \\[7pt]
$4$ & $\ftig$ & $\dfrac{56415370682}{\Delta}$ & $\Big(\dfrac{109}{100},\,\dfrac{1091}{1000},\,\dfrac{2}{5}\Big)$ & $\dfrac{1658129}{\Delta_6}$ & $\dfrac{3}{\Delta}$ & $P_4 = -R_4(X),\; Q_4 = R_4(X)$ (degree $1$) \\[7pt]
$5$ & $\fsm$ & $\dfrac{350873570}{\Delta}$ & $\Big(\dfrac{1037}{1000},\,\dfrac{4153}{4000},\,\dfrac{1}{5}\Big)$ & $\dfrac{3355048}{\Delta_6}$ & $\dfrac{57619}{\Delta}$ & $P_5(X)$ (degree $12$),\; $Q_5 = -X$ \\
\bottomrule
\end{tabular}
\[
\begin{aligned}
 \Delta P_2(X) &= 91987193366 - 494518221970 X + 403975324766 X^2 - 99055436 X^3\\
   &\quad -27080072 X^7 - 217490491 X^8 - 7730415 X^9 - 10946266 X^{11}\\
   &\quad +475570792 X^{13} + 8681386426 X^{14},\\
 \Delta R_3(X) &= 980543369477 - 19456630523 X,\\
 \Delta R_4(X) &= 930767036298 - 69232963702 X,\\
 \Delta P_5(X) &= 963782504048 - 7609745775 X - 26371854429 X^3 + 2235895748 X^{12}.
\end{aligned}
\]
\end{table}

\begin{theorem}[Six-channel certificate]\label{thm:cert}
The sequence $H=(H_k)_{k\ge0}$ is dominated, and
\[
  D(H)\;=\;H_0-\sum_{k=1}^\infty|H_k|\;\ge\;\ccert-\dcert\;=\;0.7119675532\ldots,
\]
hence $\KGC\le1/(\ccert-\dcert)\approx1.4045583894957867$.
The exact values of $\ccert-\dcert$ and $1/(\ccert-\dcert)$ are given in Computation~\ref{comp:rat}(4).
\end{theorem}

\begin{remark}[Cancellation across channels]\label{rem:cancel}
The first nonlinear coefficient already shows how cancellation works.
Split $H_1=A+B$, where $A=w_3h^{(3)}_1+w_4h^{(4)}_1$ comes from the reflected pair and $B$ from the other four channels.
Weighting the coefficient estimates in Computation~\ref{comp:head}(c) gives
\[
 \begin{aligned}
   687.25&<10^6 A<687.28,\\
  -686.18&<10^6 B<-685.85,\\
     1.08&<10^6 H_1<1.43 .
 \end{aligned}
\]
In the last line we sum all six contributions before rounding.
The remaining coefficient is about two thousandths of either contribution.
Section~\ref{sec:why-mix} explains why mixing the two groups is necessary.
\end{remark}

\subsection{Correlation matrices and Schur denominators}\label{sec:schur-def}
To bound the tails in Section~\ref{sec:tails}, we represent each odd series $f_{h^{(p)}}(t)$ for $0<t<1$ as a Gaussian correlation integral with $2\times2$ cross-covariance matrix $\Gamma_p(t)$ and continue this integral holomorphically in $t$.
For the smoothed channels, absorbing the rotation and the added noise modifies both sides of the cross-covariance (Lemma~\ref{lem:six-corr}).
On an inner circle $|t|=\varrho_p>1$, splitting off symmetric Gaussian weights of parameter $\beta_p>0$ bounds $|f_{h^{(p)}}(t)|^2$ pointwise by $1/\Lambda_{\beta_p}(\Gamma_p(t))$, where $\Lambda_\beta(\Gamma)$ is the Schur denominator defined below (Lemma~\ref{lem:schur}).
Write
\[
  U:=\begin{pmatrix}c_\theta&s_\theta\\-s_\theta&c_\theta\end{pmatrix},\qquad
  M:=U^{\mathsf{T}}\begin{pmatrix}1&0\\0&s_\eta\end{pmatrix}U ,
\]
with the constants of~\eqref{eq:smooth-params}. For $t\in\C$ define the complex symmetric matrices
\begin{equation}\label{eq:Gamma-p}
  \Gamma_p(t):=
  \begin{cases}
    M\,\diag\bigl(tP_p(t^2),\,-t^3\bigr)\,M, & p\in\{0,1,5\},\\[2pt]
    \diag\bigl(tP_2(t^2),\,0\bigr), & p=2,\\[2pt]
    \diag\bigl(-tR_p(t^2),\,tR_p(t^2)\bigr), & p\in\{3,4\},
  \end{cases}
\end{equation}
and parametrize the first-quadrant arc of the circle of radius $\varrho>0$ by
\begin{equation}\label{eq:chart}
  t_\varrho(\sigma)\;:=\;\varrho\,\frac{1-\sigma^2+2\ii\sigma}{1+\sigma^2},\qquad \sigma\in[0,1],
\end{equation}
so that $t_\varrho(\sigma)=\varrho e^{\ii\vartheta}$ with $\sigma=\tan(\vartheta/2)$.

\begin{definition}[Schur denominator]\label{def:schur}
Let $\Gamma$ be a complex symmetric $2\times2$ matrix with $\det(I-\Gamma^2)\ne0$ and let $\beta>0$. Put
\[
  \sA:=(I-\Gamma^2)^{-1},\qquad \sC:=\Gamma\,(I-\Gamma^2)^{-1},\qquad \sZ:=\RePart\sA-\beta I,\qquad \sC_r:=\RePart\sC,\quad\sC_i:=\ImPart\sC ,
\]
with entrywise real and imaginary parts. The pair $(\Gamma,\beta)$ is \emph{admissible} if $\sZ$ and $\sT:=\sZ-\sC_r\sZ^{-1}\sC_r$ are positive definite. In this case we put $\sE:=\frac12\bigl(\sC_r\sZ^{-1}\sC_r+\sC_i\sZ^{-1}\sC_i\bigr)$, which is positive semidefinite, and
\[
  \Lambda_\beta(\Gamma)\;:=\;16\,\beta^2\,\bigl|\det(I-\Gamma^2)\bigr|^2\,\det\sZ\;\det(\sT+\beta I)\;\det(\sT+2\sE+\beta I)\;>\;0.
\]
\end{definition}

\subsection{The finite computations}\label{sec:computations}
We group the finite checks by their role in the proof.
Computations~\ref{comp:sos}--\ref{comp:head} control the maps and the first $251$ coefficients.
Computations~\ref{comp:reg} and~\ref{comp:mean} control the tails.
The last two computations assemble the error budget and compare the result with Haagerup's value.
Lean verifies the estimates needed from each computation. Appendix~\ref{app:comp} describes the algorithms.
The independent scripts in \path{anc/scripts/} use rational arithmetic for the head bound and numerical checks for the overlap tables and circle integrals.

\begin{computation}[Sums of squares]\label{comp:sos}
For each of $\ftig$ and $\Tcell$, the cell table and its witness satisfy~\eqref{eq:sos-cond} on all $4096$ cells.
The kernel checks these integer inequalities in \texttt{tig\_sos\_ok} and \texttt{tcell\_sos\_ok}.
The script \path{03_cell_maps.py} repeats the check.
\end{computation}

\begin{computation}[Overlaps of $\ftig$]\label{comp:mu}
For $0\le n\le250$ the integer endpoints $\mu_n^-,\mu_n^+$ of the table \texttt{tigMuList} satisfy
\[
   \mu_n^-\le 2^{128}\mu_n(\ftig)\le \mu_n^+,\qquad
   \mu_n^+-\mu_n^-\le 2^{48}.
\]
Integer interval arithmetic in~\eqref{eq:mu-tiger} starts with bounds at scale $2^{-1024}$ on the unnormalized radial integrals $I_{n,\alpha,i}=\sqrt{(n+\alpha)!/n!}\,J_{n,\alpha,i}$ (Appendices~\ref{app:laguerre} and~\ref{app:overlaps}).
See \texttt{tig\_mu\_ok} and \texttt{mem\_muTigOf} in Lean and the script \path{04_overlaps.py}.
\end{computation}

\begin{computation}[Energies of $\fsm$]\label{comp:energies}
For the $21168$ pairs $(d_1,d_2)$ with $d_1+d_2$ odd and $d_1+3d_2\le501$, the integer endpoints in \texttt{tcellRows} satisfy
\[
   0\le e^-_{d_1,d_2}\le 2^{128}E_{\fsm}(d_1,d_2)\le e^+_{d_1,d_2},\qquad
   e^+_{d_1,d_2}-e^-_{d_1,d_2}\le2^{90}.
\]
At total degree $2k+1$, we evaluate the rotated energy formula~\eqref{eq:energy-sm} of Appendix~\ref{app:smooth} individually only for $d_2\le14+\lfloor k/3\rfloor$.
This gives $10508$ individual enclosures.
Subtracting their lower bounds from an upper bound on the total energy at each degree gives a common enclosure $[0,2^{-38}]$ for the remaining $10660$ entries (Appendix~\ref{app:smooth}).
See \texttt{tcell\_rows\_ok} and \texttt{ChiPacked.table\_sound} in Lean and the script \path{04_overlaps.py}.
\end{computation}

\begin{computation}[Head]\label{comp:head}
\emph{(a)} The tables have the widths stated in Computations~\ref{comp:mu} and~\ref{comp:energies}, and their lower endpoints satisfy
\[
  \sum_{n=0}^{250}|\mu_n^-|\le2^{128},\qquad e^-_{d_1,d_2}\ge0,\qquad\sum_{d_1,d_2}e^-_{d_1,d_2}\le2^{128} .
\]

\emph{(b)} Let $\widetilde H$ be the integer polynomial of degree at most $250$ produced by the fixed-point algorithm of Appendix~\ref{app:head} from the lower endpoints $\mu_n^-$, $e^-_{d_1,d_2}$ and the parameters of Table~\ref{tab:cert}. Then, in exact integer arithmetic,
\begin{equation}\label{eq:head-int}
  \sum_{k=0}^{250}\bigl|[X^k]\widetilde H-\lfloor2^{80}\ccert\rfloor\,\delta_{k,0}\bigr|+2\times10^{17}\;\le\;\lfloor2^{80}\,\eta_{\mathrm{cert}}\rfloor .
\end{equation}
By Proposition~\ref{prop:head-sound}, (a) and (b) give a bound uniform over the input intervals.
In the finite head formulas~\eqref{eq:head-sm}--\eqref{eq:head-tig} of Section~\ref{sec:head}, allow each $\mu_n(\ftig)$ and $E_{\fsm}(d_1,d_2)$ to vary independently in the corresponding interval from Computations~\ref{comp:mu} and~\ref{comp:energies}.
If $\tilde h^{(p)}_k$ denotes the resulting coefficients, then
\begin{equation}\label{eq:head-all}
  \Bigl|\sum_{p=0}^5w_p\tilde h^{(p)}_0-\ccert\Bigr|+\sum_{k=1}^{250}\Bigl|\sum_{p=0}^5w_p\tilde h^{(p)}_k\Bigr|\;\le\;\eta_{\mathrm{cert}} .
\end{equation}

\emph{(c)} We also record two quantities for each channel separately.
Write $W_{250}(h)=\sum_{k=0}^{250}(-1)^k h_k$.
The integers in the following table satisfy
\begin{equation}\label{eq:readouts}
 |10^8\tilde h^{(p)}_1-a_p|\le17,\qquad
 |10^8 W_{250}(\tilde h^{(p)})-b_p|\le17 .
\end{equation}
\[
\begin{array}{c|rrrrrr}
p&0&1&2&3&4&5\\\hline
a_p & -57423&-151310&-38831729&6145049&1205473&-542090\\
b_p &71191988&71191988&71112804&71290128&71290128&71191988
\end{array}
\]
The first row measures cancellation in the mixture.
Together with Proposition~\ref{prop:tails}, the second row gives
$|W(h^{(p)})-10^{-8}b_p|\le17\cdot10^{-8}+\tau_p$.
Both rows use the same integer polynomials as (b), as explained in Appendix~\ref{app:head}.
In Lean, the integer checks for (a)--(c) are \texttt{head\_sum\_ok} and \texttt{Head.samples\_ok}, turned into the real enclosures via \texttt{Head.Accurate.enclose} and \texttt{certificate\_readouts}; the scripts \path{05_head.py} and \path{07_alternating_sums.py} check the head bound and the alternating sums in rational interval arithmetic.
\end{computation}

\begin{computation}[Positivity on the outer circles]\label{comp:reg}
For every $p\in\{0,\dots,5\}$ and $\sigma\in[0,1]$, put $t=t_{r_{\mathrm{reg},p}}(\sigma)$.
Then $I-\RePart\Gamma_p(t)$ and $I+\RePart\Gamma_p(t)$ are positive definite.
We check this on dyadic subintervals of $[0,1]$ using quadratic Taylor models at scale $2^{-64}$ (Appendix~\ref{app:taylor}).
In Lean, \path{Haagerup/TaylorHardySound.lean} turns \texttt{reg0\_ok} through \texttt{reg5\_ok} into the three \texttt{kerPos\_on\_ball} lemmas.
The script \path{06_tails.py} checks the outer circles numerically.
\end{computation}

\begin{computation}[Circle means]\label{comp:mean}
Fix $p\in\{0,\dots,5\}$. For $0\le\sigma\le1$ the pair $(\Gamma_p(t_{\varrho_p}(\sigma)),\beta_p)$ is admissible.
For every continuous $g:[0,1]\to\R$ we have
\[
  g(\sigma)\le\frac{1}{(1+\sigma^2)\,\Lambda_{\beta_p}(\Gamma_p(t_{\varrho_p}(\sigma)))}\quad(0\le\sigma\le1)
  \quad\Longrightarrow\quad
  \frac4\pi\int_0^1g(\sigma)\,d\sigma\le B_p .
\]
On each dyadic subinterval we use a Taylor model at scale $2^{-64}$ to bound the displayed majorant by a quadratic polynomial, then integrate the polynomial exactly (Appendix~\ref{app:taylor}).
In Lean, \texttt{mean0\_ok} through \texttt{mean5\_ok} yield the three mean-square bounds listed in Appendix~\ref{app:lean}.
The script \path{06_tails.py} computes the integrals numerically.
\end{computation}

\begin{computation}[Rational arithmetic of the certificate]\label{comp:rat}
The parameters in Table~\ref{tab:cert}, \eqref{eq:smooth-params} and~\eqref{eq:cert-consts} satisfy the following rational relations.
\begin{enumerate}
\item The weights satisfy $w_p\ge0$ and $\sum_{p=0}^5w_p=1$.
\item We have $\lone{P_p}\le1$ for $p\in\{0,1,2,5\}$ and $\lone{R_p}\le1$ for $p\in\{3,4\}$.
The rotations satisfy $c_\theta^2+s_\theta^2=s_\eta^2+c_\eta^2=1$.
\item For each $p$ we have $1<\varrho_p<r_{\mathrm{reg},p}$, $\beta_p>0$, $\tau_p\ge0$ and
$B_p\,\varrho_p^{-1006}\le\tau_p^2\,(1-\varrho_p^{-4})$.
\item The total allowance satisfies $\eta_{\mathrm{cert}}+\sum_pw_p\tau_p=\dcert<\ccert$, with
\[
  \ccert-\dcert=\frac{711967553274152967940951}{10^{24}},\quad
  \frac1{\ccert-\dcert}=\frac{10^{24}}{711967553274152967940951}\le1.40456.
\]
\end{enumerate}
Lean checks these comparisons in \texttt{certificate\_allowance}, \texttt{isBound\_cert}, \texttt{certificate\_value} and \texttt{isBound}.
The script \path{01_certificate_arithmetic.py} uses exact rational arithmetic.
\end{computation}

\begin{computation}[Rational arithmetic for $\gd$]\label{comp:gd}
For the polynomial enclosure of $\gd$ in Lemma~\ref{lem:gd-upper}, define the cosine moments $m_0=1$, $m_1=0$ and $m_{j+2}=\frac{j+1}{j+2}m_j$, and set
\[
  a_k=\frac{m_{2k}}{3^k},\qquad p_n(x)=\sum_{k=0}^n a_k x^k,\qquad
  q=\frac12\sum_{k=0}^{14}a_k(m_k+m_{k+1}).
\]
With the rational enclosure $\pi_-<\pi<\pi_+$ of~\eqref{eq:pi} below and $s=1.41421357$, we have $s^2>2$, $p_{14}(\pm1)>0$ and
\[
 0.711958633 < \frac{q\pi_-}{2s\,p_{14}(-1)},\qquad
 \frac{q\pi_+}{2p_{14}(1)} < 0.711958683,\qquad
 1.40456\cdot0.711958683<1 .
\]
The corresponding Lean proofs are \texttt{gammaDagger\_bounds} and \texttt{inv\_gammaDagger\_gt}.
The script \path{02_gamma_dagger.py} checks the rational comparisons.
\end{computation}

\begin{proposition}\label{prop:channels-dominated}
Each of the six triples~\eqref{eq:six-channels} satisfies the hypotheses of Proposition~\ref{prop:channel}. Hence $h^{(p)}\in\Scl$ and $\sum_k|h^{(p)}_k|\le1$ for every $p$, and $H\in\Scl$.
\end{proposition}

\begin{proof}
The maps are measurable of charge one with values in $\overline{\D}$ by Lemmas~\ref{lem:cell-basic}, \ref{lem:sos}, \ref{lem:smooth-basic} and Computation~\ref{comp:sos}; the polynomials have $\ell^1$ norm at most one by Computation~\ref{comp:rat}(2); and $H\in\Scl$ by Computation~\ref{comp:rat}(1) and Lemma~\ref{lem:transfer}.
\end{proof}

\section{The head}\label{sec:head}
For the first $251$ coefficients we retain the signs until after the six series have been combined.
Each coefficient depends on finitely many terms because the lowest possible power of $X$ grows with the Hermite degree.
The following formulas collect precisely the inputs used by Computation~\ref{comp:head}.
\begin{proposition}[Head formulas]\label{prop:head-formulas}
For $0\le k\le250$,
\begin{align}
  h^{(p)}_k&=\sum_{\substack{d_1+d_2\ \mathrm{odd}\\ d_1+3d_2\le 2k+1}}(-1)^{d_2}\,E_{\fsm}(d_1,d_2)\ \bigl[X^{\,k-(d_1+3d_2-1)/2}\bigr]\,P_p(X)^{d_1}\qquad(p\in\{0,1,5\}),\label{eq:head-sm}\\
  h^{(2)}_k&=\sum_{m=0}^k r_m\, [X^{k-m}]\, P_2(X)^{2m+1},\label{eq:head-phase}\\
  h^{(p)}_k&=\sum_{n=0}^k \mu_n(\ftig)\, [X^{k-n}]\, R_p(X)^{2n+1}\qquad(p\in\{3,4\}).\label{eq:head-tig}
\end{align}
\end{proposition}

\begin{proof}
Apply Lemmas~\ref{lem:banded}, \ref{lem:phase-energy} and~\ref{lem:anti} to the triples in~\eqref{eq:six-channels}.
\end{proof}
The numbers on the right are enclosed by Computations~\ref{comp:mu} and~\ref{comp:energies}, and $r_m=\frac\pi4\hat r_m$ with rational $\hat r_0=1$, $\hat r_{m+1}=\hat r_m\frac{(2m+1)^2}{4(m+1)(m+2)}$ and
\begin{equation}\label{eq:pi}
  \pi_-:=3.14159265358979323846\;<\;\pi\;<\;3.14159265358979323847=:\pi_+ .
\end{equation}

\begin{proposition}[Head bound]\label{prop:head}
$|H_0-\ccert|+\sum_{k=1}^{250}|H_k|\le\eta_{\mathrm{cert}}=6657850/10^{12}$.
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:head-formulas} and Computations~\ref{comp:mu} and~\ref{comp:energies}, the $h^{(p)}_k$ are among the $\tilde h^{(p)}_k$ of Computation~\ref{comp:head}; apply~\eqref{eq:head-all}.
\end{proof}

\section{The tails}\label{sec:tails}

It remains to bound $\sum_{k>250}|h^{(p)}_k|$ for each channel $p$.
The key is to continue the odd power series $f_{h^{(p)}}(t)$ from Section~\ref{sec:theory} beyond the unit disk.
For $0<t<1$ we express it as a Gaussian integral in which only the density depends on $t$.
This representation continues holomorphically to $|t|<r_{\mathrm{reg},p}$.
A bound on its mean square at radius $\varrho_p>1$ then controls the tail by Parseval's identity.

\subsection{Correlations as Gaussian integrals}
For a complex symmetric $2\times2$ matrix $\Gamma$ with $\det(I-\Gamma^2)\ne0$ let $\sA$, $\sC$ be as in Definition~\ref{def:schur}, and for $x,y\in\R^2$ put $q_\Gamma(x,y):=x^{\mathsf{T}}\sA\,x+y^{\mathsf{T}}\sA\,y-2\,x^{\mathsf{T}}\sC\,y$. Let $\Om$ be the set of complex symmetric $2\times2$ matrices $\Gamma$ such that $I-\RePart\Gamma$ and $I+\RePart\Gamma$ are positive definite.

\begin{lemma}\label{lem:kerpos}
Let $\Gamma\in\Om$. Then $\det(I-\Gamma)\ne0$, $\det(I+\Gamma)\ne0$, and there is $\mathfrak{c}>0$, uniform on compact subsets of $\Om$, such that $\RePart q_\Gamma(x,y)\ge\mathfrak{c}\,(|x|^2+|y|^2)$ for all $x,y\in\R^2$.
\end{lemma}

\begin{proof}
Let $\mathsf{J}\in\{I-\Gamma,I+\Gamma\}$. For $z\ne0$, $\RePart(z^*\mathsf{J}z)=z^*(\RePart \mathsf{J})z>0$, so $\mathsf{J}$ is invertible, and for real $v\ne0$ and $z=\mathsf{J}^{-1}v$, $\RePart(v^{\mathsf{T}}\mathsf{J}^{-1}v)=\RePart\overline{z^*\mathsf{J}z}>0$. Since $\sA\pm\sC=(I\mp\Gamma)^{-1}$,
\begin{equation}\label{eq:q-split}
  q_\Gamma(x,y)\;=\;\tfrac12\,(x-y)^{\mathsf{T}}(I-\Gamma)^{-1}(x-y)+\tfrac12\,(x+y)^{\mathsf{T}}(I+\Gamma)^{-1}(x+y),
\end{equation}
and $\mathfrak{c}$ is the smaller of the least eigenvalues of the two real parts.
\end{proof}

\begin{definition}\label{def:theta-matrix}
Let $F,G:\C^2\to\overline{\D}$ be Borel functions and $\Gamma\in\Om$. Define
\[
  \Theta_{F,G}[\Gamma]\;:=\;\frac{1}{(2\pi)^{4}\det(I-\Gamma^2)}\int_{(\R^2)^4}\overline{F\Bigl(\frac{x+\ii\xi}{\sqrt2}\Bigr)}\;G\Bigl(\frac{y+\ii\upsilon}{\sqrt2}\Bigr)\;e^{-\frac12q_\Gamma(x,y)-\frac12q_\Gamma(\xi,\upsilon)}\;dx\,d\xi\,dy\,d\upsilon ,
\]
and $\Theta_F[\Gamma]:=\Theta_{F,F}[\Gamma]$. The integral converges absolutely by Lemma~\ref{lem:kerpos}.
\end{definition}

\begin{lemma}[Real covariances]\label{lem:real-cov}
Let $\Gamma\in\Om$ be real, and let $X,Y$ be random vectors in $\C^2$ such that $\sqrt2\,(\RePart X,\RePart Y)$ and $\sqrt2\,(\ImPart X,\ImPart Y)$ are independent centered Gaussian vectors in $\R^4$, each with covariance $\bigl(\begin{smallmatrix}I&\Gamma\\ \Gamma&I\end{smallmatrix}\bigr)$. Then $\E[\overline{F(X)}\,G(Y)]=\Theta_{F,G}[\Gamma]$ for Borel $F,G:\C^2\to\overline{\D}$.
\end{lemma}

\begin{proof}
In the sum and difference coordinates, the covariance $\Sigma$ has blocks $I+\Gamma$ and $I-\Gamma$, both positive definite.
Thus $\det\Sigma=\det(I-\Gamma^2)$ and
$\Sigma^{-1}=\bigl(\begin{smallmatrix}\sA&-\sC\\ -\sC&\sA\end{smallmatrix}\bigr)$.
Multiplying the two Gaussian densities gives the factor $(\det\Sigma)^{-1}$ and the exponent in Definition~\ref{def:theta-matrix}.
\end{proof}

In particular $\Theta_{G,G}[\diag(\rho_1,\rho_2)]=\Theta_G(\rho_1,\rho_2)$ for real $\rho_1,\rho_2\in(-1,1)$.

We need continuation only along the polynomial paths
\[
  \Gamma(t)=N\diag\bigl(tP(t^2),tQ(t^2)\bigr)N ,
\]
where $N$ is real symmetric and $P,Q$ have real coefficients.
For complex $t$ the brackets in $\Theta_{F,G}[\Gamma(t)]$ denote the continued integral.

\begin{lemma}[Holomorphy]\label{lem:holo}
Suppose $\Gamma(t)\in\Om$ for $|t|<r$ along such a path.
For Borel maps $F,G:\C^2\to\overline{\D}$ the function $t\mapsto\Theta_{F,G}[\Gamma(t)]$ is holomorphic on this disk.
\end{lemma}

\begin{proof}
On any compact subset of this disk the smallest eigenvalues in Lemma~\ref{lem:kerpos} have a common positive lower bound and $|\det(I-\Gamma(t)^2)|$ stays away from zero.
A single integrable Gaussian therefore dominates the integrand including its prefactor.
This gives continuity by dominated convergence and allows us to integrate around triangles under the integral sign.
The inner contour integrals vanish by holomorphy in $t$, so Morera's theorem applies.
\end{proof}

\begin{lemma}[Reduction to the boundary]\label{lem:maxprinc}
Let $\Gamma$ be a path of the above form and let $r>0$. If $I\pm\RePart\Gamma(t)$ are positive definite for all $t=t_r(\sigma)$, $\sigma\in[0,1]$, then $\Gamma(t)\in\Om$ for all $|t|\le r$.
\end{lemma}

\begin{proof}
Since $\Gamma(-t)=-\Gamma(t)$ and $\Gamma(\overline t)=\overline{\Gamma(t)}$, the hypothesis gives $\Gamma(t)\in\Om$ on the whole circle $|t|=r$. For a real unit vector $v$, $u_v(t):=\RePart(v^{\mathsf{T}}\Gamma(t)v)$ is harmonic with $|u_v|<1$ on the circle, hence on the disk by the maximum principle.
\end{proof}

\subsection{The six correlation functions}
Let $\Trot(z):=\Tcell(Uz)$, and put $\Phi_p:=\Trot$ for $p\in\{0,1,5\}$, $\Phi_2(z_1,z_2):=\ph(z_1)$ and $\Phi_p:=\ftig$ for $p\in\{3,4\}$.

\begin{lemma}\label{lem:six-corr}
For every $p\in\{0,\dots,5\}$ and every real $t$ with $0<t<1$, the matrix $\Gamma_p(t)$ is real and belongs to $\Om$, and $\Theta_{\Phi_p}[\Gamma_p(t)]=\sum_{k=0}^\infty h^{(p)}_k\,t^{2k+1}$.
\end{lemma}

\begin{proof}
For the polynomials $(P,Q)$ of channel $p$, set $\rho_1=tP(t^2)$, $\rho_2=tQ(t^2)$ and $D=\diag(\rho_1,\rho_2)$.
We have $|\rho_j|\le t$.
By Proposition~\ref{prop:channel}(2) the required series equals $\Theta_{G_p}(\rho_1,\rho_2)$.
For $p\in\{2,3,4\}$ we have $G_p=\Phi_p$ and $\Gamma_p(t)=D$, so Lemma~\ref{lem:real-cov} gives the claim.

For $p\in\{0,1,5\}$ we first absorb the smoothing into the covariance.
With $M$ as in Section~\ref{sec:schur-def} put $M'=c_\eta U^{\mathsf T}\diag(0,1)U$.
Then $M^2+(M')^2=I$, and~\eqref{eq:smooth-map} gives
\[
  \fsm(z)=\E_{\mathbf g}\Trot(Mz+M'\mathbf g),\qquad \mathbf g\sim\gCC .
\]
Let $(X,Y)$ be as in Lemma~\ref{lem:mehler2} with correlations $\rho_1,\rho_2$.
Take independent $\mathbf g,\mathbf g'\sim\gCC$, also independent of $(X,Y)$.
Set $\widetilde X=MX+M'\mathbf g$ and $\widetilde Y=MY+M'\mathbf g'$.
Conditioning on $(X,Y)$ gives
\[
 \Theta_{\fsm}(\rho_1,\rho_2)=
 \E\bigl[\overline{\Trot(\widetilde X)}\,\Trot(\widetilde Y)\bigr].
\]
The two marginal covariance matrices are $I$ and the cross-covariance is $MDM=\Gamma_p(t)$, since the added noises are independent.
The real and imaginary parts remain independent, with the normalization of Lemma~\ref{lem:real-cov}.
Finally $\|MDM\|_{\mathrm{op}}\le t<1$ since $M$ has eigenvalues $1,s_\eta$.
Thus $MDM\in\Om$ and Lemma~\ref{lem:real-cov} applies again.
\end{proof}

\subsection{A pointwise bound}
We split off two Gaussian weights with parameter $\beta$. Estimating the resulting operator through its squared norm preserves the cancellation from the imaginary part of the exponent.

\begin{remark}
The two circle checks play different roles.
Positivity on the outer circle puts the whole inner circle in $\Om$, by Lemma~\ref{lem:maxprinc}.
Admissibility on the inner circle gives the quantitative estimate below.
\end{remark}

\begin{lemma}[Pointwise bound]\label{lem:schur}
Let $\Gamma\in\Om$, let $\beta>0$ with $(\Gamma,\beta)$ admissible, and let $F,G:\C^2\to\overline{\D}$ be Borel maps. Then
\[
  \bigl|\Theta_{F,G}[\Gamma]\bigr|^2\;\le\;\frac{1}{\Lambda_\beta(\Gamma)} .
\]
\end{lemma}

\begin{proof}
Write $\mathbf{x}=(x,\xi)$ and $\mathbf{y}=(y,\upsilon)$ in $\R^4$.
Set $\varphi_\beta(\mathbf{x})=(\beta/\pi)e^{-\beta|\mathbf{x}|^2/2}$ and
$F_\beta(\mathbf{x})=\varphi_\beta(\mathbf{x})F((x+\ii\xi)/\sqrt2)$, and define $G_\beta$ likewise.
Then $\|F_\beta\|_2,\|G_\beta\|_2\le\|\varphi_\beta\|_2=1$.
With $\sB=\sA-\beta I$, let $L$ be the integral operator with kernel
\[
 L(\mathbf{x},\mathbf{y})=\mathfrak{k}(x,y)\mathfrak{k}(\xi,\upsilon),\qquad
 \mathfrak{k}(x,y)=\exp\bigl(-\tfrac12x^{\mathsf T}\sB x-\tfrac12y^{\mathsf T}\sB y+x^{\mathsf T}\sC y\bigr).
\]
Separating the two weights in Definition~\ref{def:theta-matrix} gives
\[
 \Theta_{F,G}[\Gamma]=\mathfrak{c}_\beta\langle F_\beta,LG_\beta\rangle,\qquad
 \mathfrak{c}_\beta=\frac{(\pi/\beta)^2}{(2\pi)^4\det(I-\Gamma^2)} .
\]
The real block matrix with diagonal blocks $\sZ$ and off-diagonal blocks $-\sC_r$ is positive definite, since its Schur complement is $\sT$.
Thus $|\mathfrak{k}|$ has Gaussian decay, justifying the uses of Fubini below.

To retain the cancellation from the imaginary part of $\sC$, we form $L^*L$ before taking absolute values.
Its kernel is $\mathfrak m(y,y')\mathfrak m(\upsilon,\upsilon')$, where
$\mathfrak m(y,y')=\int_{\R^2}\overline{\mathfrak k(x,y)}\,\mathfrak k(x,y')\,dx$.
The terms involving $x$ in the exponent are $-x^{\mathsf T}\sZ x+x^{\mathsf T}b$, with
$b=\sC_r(y+y')+\ii\sC_i(y'-y)$.
For real $b$, completing the square gives
\[
  \int_{\R^2} e^{-x^{\mathsf T}\sZ x+x^{\mathsf T}b}\,dx
   = \frac{\pi}{\sqrt{\det\sZ}}\exp\bigl(b^{\mathsf T}\sZ^{-1}b/4\bigr).
\]
Both sides are entire in each component of $b$, so the formula holds for complex $b$ as well.
The transpose here is essential. Writing $u=(y+y')/\sqrt2$, $v=(y-y')/\sqrt2$ gives
\[
 \tfrac14\RePart(b^{\mathsf T}\sZ^{-1}b)
 =\tfrac12u^{\mathsf T}\sC_r\sZ^{-1}\sC_r u
  -\tfrac12v^{\mathsf T}\sC_i\sZ^{-1}\sC_i v .
\]
Including the terms independent of $x$ and using $\sT+2\sE=\sZ+\sC_i\sZ^{-1}\sC_i$ yields
\begin{equation}\label{eq:m-abs}
 |\mathfrak m(y,y')|
 =\frac{\pi}{\sqrt{\det\sZ}}
   \exp\bigl(-\tfrac12u^{\mathsf T}\sT u-\tfrac12v^{\mathsf T}(\sT+2\sE)v\bigr).
\end{equation}
The change of variables is orthogonal. The weights add $\beta I$ to each quadratic form, so
\begin{equation}\label{eq:I-def}
 \begin{aligned}
  \mathcal I
   &:=\int_{\R^2}\!\int_{\R^2}e^{-\beta|y|^2/2}\,|\mathfrak m(y,y')|\,e^{-\beta|y'|^2/2}\,dy\,dy'\\
   &=\frac{\pi}{\sqrt{\det\sZ}}\cdot
     \frac{(2\pi)^2}{\sqrt{\det(\sT+\beta I)\,\det(\sT+2\sE+\beta I)}} .
 \end{aligned}
\end{equation}
Since $|G_\beta|\le\varphi_\beta$, the product kernel gives
\[
 \|LG_\beta\|_2^2=\langle G_\beta,L^*LG_\beta\rangle
   \le(\beta/\pi)^2\mathcal I^2 .
\]
Cauchy--Schwarz now yields $|\Theta_{F,G}[\Gamma]|^2\le|\mathfrak c_\beta|^2(\beta/\pi)^2\mathcal I^2$.
Substituting~\eqref{eq:I-def} gives $1/\Lambda_\beta(\Gamma)$.
\end{proof}

\begin{lemma}[Symmetries]\label{lem:symm}
Let $(\Gamma,\beta)$ be admissible. Then $(-\Gamma,\beta)$ and $(\overline{\Gamma},\beta)$ are admissible, and $\Lambda_\beta(-\Gamma)=\Lambda_\beta(\overline\Gamma)=\Lambda_\beta(\Gamma)$.
\end{lemma}

\begin{proof}
Replacing $\Gamma$ by $-\Gamma$ negates $\sC$, and conjugating $\Gamma$ conjugates $\sA$ and $\sC$.
Both operations preserve $\sZ$, $\sT$, $\sE$ and $|\det(I-\Gamma^2)|$.
\end{proof}

\subsection{From a circle mean to the tail}

\begin{lemma}[Hardy tail]\label{lem:hardy}
Let $(h_k)_{k\ge0}$ be an absolutely summable real sequence, let $r>1$, and let $f$ be holomorphic on $|t|<r$ with $f(t)=\sum_{k\ge0}h_k t^{2k+1}$ for $0<t<1$. Then this holds for all $|t|<r$. If moreover $1<\varrho<r$ and $\frac{1}{2\pi}\int_0^{2\pi}|f(\varrho e^{\ii\vartheta})|^2\,d\vartheta\le B$, then for every integer $K\ge0$,
\[
  \sum_{k>K}|h_k| \;\le\; \sqrt{\frac{B\,\varrho^{-(4K+6)}}{1-\varrho^{-4}}}.
\]
\end{lemma}

\begin{proof}
The identity theorem identifies the given series with the Taylor series of $f$ at zero. Parseval's identity gives $\sum_k|h_k|^2\varrho^{4k+2}\le B$. Applying Cauchy--Schwarz to $|h_k|\varrho^{2k+1}$ and $\varrho^{-(2k+1)}$ for $k>K$ and summing the geometric series gives the bound.
\end{proof}

\begin{proposition}[Tail bounds]\label{prop:tails}
For every $p\in\{0,\dots,5\}$, $\sum_{k=251}^\infty|h^{(p)}_k|\le\tau_p$.
\end{proposition}

\begin{proof}
Fix $p$ and abbreviate $r=r_{\mathrm{reg},p}$, $\varrho=\varrho_p$ and $\beta=\beta_p$.
By Computation~\ref{comp:rat}(3), $1<\varrho<r$ and $\beta>0$.
Computation~\ref{comp:reg} and Lemma~\ref{lem:maxprinc} give $\Gamma_p(t)\in\Om$ for $|t|\le r$.
Thus $f_p(t)=\Theta_{\Phi_p}[\Gamma_p(t)]$ is holomorphic on $|t|<r$ by Lemma~\ref{lem:holo}.
On $0<t<1$ it agrees with $f_{h^{(p)}}$ by Lemma~\ref{lem:six-corr}.

Each point of $|t|=\varrho$ has the form $\pm t_0$ or $\pm\overline{t_0}$ with $t_0=t_\varrho(\sigma)$ on the first quadrant.
By Computation~\ref{comp:mean} and Lemmas~\ref{lem:symm} and~\ref{lem:schur}, all four values of $|f_p(t)|^2$ are bounded by $1/\Lambda_\beta(\Gamma_p(t_0))$.
Let $g(\sigma)$ be the average of these four squared moduli divided by $1+\sigma^2$.
It is continuous and satisfies the hypothesis of Computation~\ref{comp:mean}.
Summing over the four quadrants with $d\vartheta=2\,d\sigma/(1+\sigma^2)$ therefore gives
\[
  \frac1{2\pi}\int_0^{2\pi}\bigl|f_p(\varrho e^{\ii\vartheta})\bigr|^2d\vartheta
  =\frac4\pi\int_0^1g(\sigma)\,d\sigma\le B_p .
\]
Lemma~\ref{lem:hardy} with $K=250$ ($4K+6=1006$) and Computation~\ref{comp:rat}(3) give the claim.
\end{proof}

\section{Proof of the main theorem}\label{sec:proof}

\subsection{Proof of Theorem~\ref{thm:cert}}
By Proposition~\ref{prop:channels-dominated}, $H\in\Scl$. Since $H_0\ge\ccert-|H_0-\ccert|$ and $|H_k|\le\sum_pw_p|h^{(p)}_k|$,
\begin{equation}\label{eq:budget-split}
  D(H)
  \;\ge\; \ccert \;-\; \Bigl(|H_0 - \ccert| + \sum_{k=1}^{250} |H_k|\Bigr)
  \;-\; \sum_{p=0}^5 w_p \sum_{k=251}^\infty \bigl|h_k^{(p)}\bigr| .
\end{equation}
By Propositions~\ref{prop:head} and~\ref{prop:tails}, \eqref{eq:cert-consts} and Computation~\ref{comp:rat}(4), $D(H)\ge\ccert-\dcert>0$, and Lemma~\ref{lem:transfer} gives $\KGC\le1/(\ccert-\dcert)$. Numerically, $\eta_{\mathrm{cert}}=6.65785\times10^{-6}$ and $\sum_pw_p\tau_p=4.7464\ldots\times10^{-8}$: the tails contribute less than one percent of the error budget. \qed

\subsection{Comparison with \texorpdfstring{$\gd$}{gamma-dagger}}
It remains to compare a rational number with a single integral.
We use the same recurrence twice, first to build a polynomial approximation and then to integrate it.

\begin{lemma}[Enclosure of $\gd$]\label{lem:gd-upper}
Haagerup's integral satisfies $0.711958633 < \gd < 0.711958683$. In particular, $1.40456 < 1/\gd$.
\end{lemma}

\begin{proof}
Use the notation of Computation~\ref{comp:gd} and set $x=\cos 2t$, so $1+\sin^2t=(3-x)/2$.
We compare the polynomial $p_n(x)$ with the reciprocal square root by considering their ratio
\[
  F_n(x)=\sqrt{(3-x)/2}\,p_n(x).
\]
The recurrence for the moments gives $6(k+1)a_{k+1}=(2k+1)a_k$.
Consequently all but the last term cancel on differentiation,
\[
 4\sqrt{(3-x)/2}\,F_n'(x)
   =2(3-x)p_n'(x)-p_n(x)=-(2n+1)a_nx^n .
\]
This is why we use an even degree. On $[-1,1]$ the function $F_{14}$ decreases from $\sqrt2\,p_{14}(-1)$ to $p_{14}(1)$.
Multiplying these bounds by the nonnegative integrand in~\eqref{eq:gd-def} and integrating gives
\begin{equation}\label{eq:gd-integrand}
  p_{14}(1)\,\gd
  \le \int_0^{\pi/2}\cos^2t\,p_{14}(\cos 2t)\,dt
  \le \sqrt2\,p_{14}(-1)\,\gd .
\end{equation}
To evaluate the middle integral, observe that
$m_j=\pi^{-1}\int_0^\pi\cos^j u\,du$.
Indeed, integrating the derivative of $\sin u\cos^{j+1}u$ gives precisely the recurrence for $m_j$.
Substitution of $u=2t$ and $\cos^2t=(1+\cos u)/2$ now gives $q\pi/2$.
The rational comparisons in Computation~\ref{comp:gd} finish the proof.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main}}
By Theorem~\ref{thm:cert} and Computation~\ref{comp:rat}(4), $\KGC\le(\ccert-\dcert)^{-1}\le1.40456$, and by Lemma~\ref{lem:gd-upper}, $1.40456<1/\gd$. \qed

\section{Remarks}\label{sec:remarks}

\subsection{Why the certificate needs both groups}\label{sec:why-mix}
The four channels outside the reflected pair have alternating sums at most $\gd$ by Remark~\ref{rem:W-tig} and Proposition~\ref{prop:phase-ceiling}.
They cannot by themselves give $D>\gd$.
The reflected pair passes this alternating-sum test, yet a different obstruction applies to it.

\begin{proposition}[Two-coefficient obstruction]\label{prop:reflected-slope}
Let $J$ be a finite convex mixture of channels $(\ftig,-R,R)$.
Each channel may use a different real polynomial $R$ with $\lone{R}\le1$.
Then
\[
  D(J)\le J_0-|J_1|<0.710<\gd .
\]
\end{proposition}

\begin{proof}
The first inequality follows by keeping just the first term in the penalty defining $D(J)$, and the last follows from Lemma~\ref{lem:gd-upper}.
We prove the middle inequality.
Write $a=R(0)$ and $b=[X]R$, so $|a|+|b|\le1$.
With $\mu_j=\mu_j(\ftig)$, the first two coefficients in~\eqref{eq:anti-series} are
\[
  h_0=a\mu_0,\qquad h_1=b\mu_0+a^3\mu_1.
\]
To keep $h_0$ large one must take $a$ close to one.
This leaves little room for $b$ to offset the cubic term in $h_1$.

Regard $a,b$ as random variables on the channels with probabilities given by the mixture weights.
Computation~\ref{comp:mu} gives $0<\mu_0<0.771$ and $\mu_1>0.08$.
Since $a-b\le1$,
\[
  J_0=\mu_0\E[a],\qquad
  J_0-J_1=\mu_0\E[a-b]-\mu_1\E[a^3]\le\mu_0-\mu_1\E[a^3] .
\]
Both expressions bound $J_0-|J_1|$ from above.
Set $s=0.92$. If $\E[a]\le s$, the first gives $J_0-|J_1|<0.771s<0.710$.
Otherwise use the tangent to the cubic at $s$.
Even for negative $a$ we have
\[
  a^3-3s^2a+2s^3=(a-s)^2(a+2s)\ge0\qquad(-1\le a\le1).
\]
Hence $\E[a^3]\ge3s^2\E[a]-2s^3>s^3$.
The second gives $J_0-|J_1|<0.771-0.08s^3<0.710$.
\end{proof}

A mixture of the six channels in Table~\ref{tab:cert} can therefore have slope greater than $\gd$ only if it gives positive weight to both groups.

\subsection{How close the certificate is to its ceiling}
How much could we gain by sharpening the error estimates while keeping the six channels and their weights fixed?
Using $W(h^{(p)})\le10^{-8}(b_p+17)+\tau_p$ from Computation~\ref{comp:head}(c) and Proposition~\ref{prop:tails}, we find
\[
  0.711967553 < \ccert-\dcert \le D(H) \le W(H)
  =\sum_p w_p W(h^{(p)}) < 0.711975455 .
\]
Thus even exact knowledge of the slope could improve the certified lower bound on $D(H)$ by less than $8\times10^{-6}$.

There is also a limit independent of the weights.
Consider any finite mixture of channels as in Proposition~\ref{prop:channel} of the forms
$(\fsm,P,Q)$ with $P(-1)=Q(-1)=1$,
$(\ftig,-R,R)$ with $R(-1)=1$, or phase channels; the first two families have the boundary values at $-1$ in Table~\ref{tab:cert}, while phase channels need no condition at $-1$.
Remark~\ref{rem:W-tig} and Proposition~\ref{prop:phase-ceiling} give $W<0.7129015$ for each channel.
Hence the slope of the mixture is at most $0.7129015$.
Whenever the slope is positive, its reciprocal exceeds $1.40271$.
This limitation concerns the transfer argument for this family of maps.

\subsection{Unimodular rounding maps}\label{sec:unimodular}
The maps $\ftig$ and $\fsm$ take values in the closed unit disk.
We can approximate their channel series arbitrarily well using maps of modulus one, as in~\cite{Haa87,HJM26}.

\begin{proposition}[Unimodular maps suffice]\label{prop:unimodular}
Let $H=\sum_pw_ph^{(p)}$ be a convex combination of channel series of triples $(G_p,P_p,Q_p)$ as in Proposition~\ref{prop:channel}. For every $\epsilon>0$ there are triples $(G'_p,P'_p,Q'_p)$ as in Proposition~\ref{prop:channel} with $|G'_p|=1$ almost everywhere whose mixture $H'$ with the same weights satisfies $\sum_{k\ge0}|H'_k-H_k|<\epsilon$, hence $D(H')>D(H)-\epsilon$. In particular, the bound $\KGC\le1.40456$ is obtained from Lemma~\ref{lem:transfer} with rounding maps of two Gaussian coordinates that are unimodular almost everywhere.
\end{proposition}

\begin{proof}
It suffices to approximate one channel in $\ell^1$.
Indeed, taking a convex combination preserves the error bound, and
$|D(h)-D(h')|\le\sum_k|h_k-h'_k|$.

We first replace the map $G$ by maps of modulus one while preserving its low-degree Hermite coefficients in the limit.
Let $u(z)=\ph(G(z))$ where $G(z)\ne0$, and $u(z)=\ph(z_1)$ elsewhere, with $\ph(0)=0$.
For $w\in\C$ let $s(w)$ be the sign of $\RePart w$ if this is nonzero and the sign of $\ImPart w$ otherwise, with $s(0)=0$.
Put
\[
  s_j(z)=s\bigl((z_1\overline{z_2})^{2^j}\bigr),\qquad
  G_j(z)=G(z)+\ii\,u(z)\sqrt{1-|G(z)|^2}\,s_j(z).
\]
Simultaneous rotation leaves $s_j$ invariant, so $G_j$ has charge one.
Off the coordinate axes the added term is perpendicular to $G$ and has squared modulus $1-|G|^2$.
On the axes it vanishes. Thus $|G_j|\le1$ everywhere with equality almost everywhere.

The functions $s_j$ are orthonormal in $L^2(\gCC)$.
Indeed, rotating $z_1$ alone by $\pi/2^j$ changes the sign of $s_j$ and fixes every $s_k$ with $k>j$.
By Bessel's inequality $s_j$ tends weakly to zero.
Multiplication by the fixed bounded factor preserves weak convergence, so $G_j$ tends weakly to $G$.
Each bidegree involves only finitely many Hermite coefficients. Thus $E_{G_j}(d_1,d_2)\to E_G(d_1,d_2)$.

To control all degrees at once, replace $P,Q$ by $rP,rQ$ with $0<r<1$.
In~\eqref{eq:bivar-kernel} this multiplies the term of bidegree $(d_1,d_2)$ by $r^{d_1+d_2}$.
For $G$ the dilated series tends in $\ell^1$ to the original series as $r\uparrow1$, by summability of the energies.
For fixed $r$, the difference between the dilated series for $G_j$ and $G$ tends to zero in $\ell^1$ by dominated convergence, with summable majorant $2r^{d_1+d_2}$.
Choose $r$ close to one and then $j$ large.
For our certificate $\epsilon=10^{-7}$ suffices, since $0.711967553-10^{-7}>1/1.40456$.
\end{proof}

\subsection{Computer assistance}
Numerical optimization supplied the two cell maps, their sums-of-squares witnesses, the polynomials and the weights.
To verify the result one needs only the resulting data.
Appendix~\ref{app:comp} explains the eight computations, and Appendix~\ref{app:lean} gives instructions for checking the proof in Lean~4.

\appendix

\section{The computations}\label{app:comp}

We give the algorithms for Computations~\ref{comp:sos}--\ref{comp:mean} and the error estimates that turn their integer outputs into bounds on the channel coefficients.
Lean proves the consequences used in Theorem~\ref{thm:main}. Appendix~\ref{app:lean} explains where the formal proof takes a different route.
Computations~\ref{comp:rat} and~\ref{comp:gd} require only rational arithmetic.

\subsection{Interval arithmetic}\label{app:interval}
Integers $\mathrm{lo}\le\mathrm{hi}$ \emph{enclose} $x$ at scale $2^{-b}$ if $\mathrm{lo}\le2^bx\le\mathrm{hi}$.
We add endpoints exactly and round products and quotients outward.
To reduce an enclosure to a midpoint at a coarser scale, round the endpoints outward at that scale and take the floor of their mean.
The algorithm checks that the new endpoints differ by at most two, so the midpoint error is at most one unit.
For $|x-a|\le1$ and $|y-b|\le1$ we use
\begin{equation}\label{eq:dot-err}
  |xy-ab|=|a(y-b)+(x-a)y|\le |a|+|b|+1 .
\end{equation}
Computation~\ref{comp:sos} is exact. In each cell we encode the real and imaginary coefficient lists of $C_{i,j}$ and $S_{i,j}$ in base $B=2^{64}$. For two such lists $u,v$, the product of $\sum_{\ell=0}^{35}u_\ell B^\ell$ and $\sum_{\ell=0}^{35}v_\ell B^{35-\ell}$ has coefficient $\sum_{d=0}^{35-m}u_{d+m}v_d$ at $B^{35+m}$. Adding and subtracting these products gives the real and imaginary parts of $\kappa_m$ at this position. Each correlation sum has at most $36$ terms. Each combined coefficient uses at most four such sums, with inputs of magnitude at most $2^{25}$.
Its magnitude is therefore at most $36\cdot4\cdot2^{50}$, within the looser bound $36^2\cdot4\cdot2^{50}<2^{63}$ used in Lean. Adding $2^{63}$ in every position puts all digits in $[0,B)$, so they can be read off exactly. The kernel checks~\eqref{eq:sos-cond} one row of $64$ cells at a time.

\subsection{Laguerre integrals over the cells}\label{app:laguerre}
By~\eqref{eq:hermite-polar} and~\eqref{eq:J-def},
\begin{equation}\label{eq:I-lag}
  J_{n,\alpha,i}=\sqrt{\frac{n!}{(n+\alpha)!}}\;I_{n,\alpha,i},\qquad I_{n,\alpha,i}:=\int_{s_i}^{s_{i+1}}s^{\alpha/2}\,L_n^{(\alpha)}(s)\,e^{-s}\,ds .
\end{equation}
We need $0\le\alpha\le18$, $0\le n\le250$ and $0\le i<64$.
At the endpoints $s_i=(3i/32)^2$ even the half-integer powers are rational.
We work at scale $2^{-1024}$, enclosing $e^{s_i}$ by its Taylor series and taking reciprocals to bound $e^{-s_i}$.

The starting integral is $I_{0,\alpha,i}=g_\alpha(s_{i+1})-g_\alpha(s_i)$, where
\[
  g_\alpha(s):=\int_0^s u^{\alpha/2}e^{-u}\,du
  =e^{-s}s^{\alpha/2+1}\sum_{k\ge0}
       \frac{2^{k+1}s^k}{(\alpha+2)(\alpha+4)\cdots(\alpha+2k+2)} .
\]
Indeed, put $u=sv$, expand $e^{s(1-v)}$ and integrate $v^{\alpha/2}(1-v)^k$ by parts.
In both series we keep the terms $k=0,\ldots,480$.
Since $s_i\le36$, each omitted term is followed by one at most $36/482$ as large. Twice the first omitted term therefore bounds the remainder.

For higher degrees put $b_{n,\alpha}(s)=s^{\alpha/2+1}e^{-s}L_n^{(\alpha)}(s)$ and $b_{-1,\alpha}=0$.
We use the three-term recurrence and the derivative identity~\cite[Section~5.1]{Sze75}
\[
  s\,\frac{d}{ds}L_n^{(\alpha)}=nL_n^{(\alpha)}-(n+\alpha)L_{n-1}^{(\alpha)} .
\]
They give $b'_{n,\alpha}(s)=s^{\alpha/2}e^{-s}\bigl((n+1)L_{n+1}^{(\alpha)}(s)-(n+\alpha/2)L_n^{(\alpha)}(s)\bigr)$.
Integrating on each cell and applying the recurrence at both endpoints yields
\begin{equation}\label{eq:lag-rec}
\begin{aligned}
  (n+1)\,I_{n+1,\alpha,i}&=\bigl(n+\tfrac\alpha2\bigr)\,I_{n,\alpha,i}+b_{n,\alpha}(s_{i+1})-b_{n,\alpha}(s_i),\\
  (n+1)\,b_{n+1,\alpha}(s)&=(2n+1+\alpha-s)\,b_{n,\alpha}(s)-(n+\alpha)\,b_{n-1,\alpha}(s),
\end{aligned}
\end{equation}
which we iterate for $n=0,\ldots,249$.
The implementation absorbs the sign from~\eqref{eq:hermite-polar} into the Laguerre polynomial.
For each $(\alpha,i)$ the kernel checks all $251$ degrees together.
For $(-1)^n I_{n,\alpha,i}$ it verifies both the midpoint $u$ at scale $2^{-608}$ and $\lfloor u/2^{416}\rfloor$ at scale $2^{-192}$.
It also checks $|u|\le2^{676}$, so the coarser midpoint has magnitude at most $2^{260}$.

\subsection{The overlaps of \texorpdfstring{$\ftig$}{f-tig}}\label{app:overlaps}
By~\eqref{eq:I-lag}, each term of~\eqref{eq:mu-tiger} is
\begin{equation}\label{eq:mu-term}
  \Bigl|\sum_{i,j} \frac{c_{m+17,i,j}}{2^{24}}\, J_{n_1,|m|,i}\, J_{n_2,|1-m|,j}\Bigr|^2
  =\frac{2^{-48}\ \bigl|\sum_{i,j} c_{m+17,i,j}\, I_{n_1,|m|,i}\, I_{n_2,|1-m|,j}\bigr|^2}{\prod_{r=1}^{|m|}(n_1+r)\ \prod_{r=1}^{|1-m|}(n_2+r)} .
\end{equation}
For a fixed mode $m$, write $a_i,b_j$ for the two sets of midpoints at scale $2^{-192}$ and $C_{ij}$ for either the real or the imaginary part of $c_{m+17,i,j}$. In the units of the integer product, summing~\eqref{eq:dot-err} with weights $|C_{ij}|$ bounds the error of $\sum_{i,j}C_{ij}a_i b_j$ by
\[
  64\,\max_{i,j}|C_{ij}|\Bigl(\sum_i|a_i|+\sum_j|b_j|\Bigr)+\sum_{i,j}|C_{ij}|.
\]
We enlarge the integer sum by this amount in both directions and divide the endpoints by $2^{216}$, rounding outward. Including the factor $2^{-24}$ from the cell table, the resulting intervals are at scale $2^{-192}$. We square the two intervals, add them, and divide by $2^{256}$ times the denominator in~\eqref{eq:mu-term}. This gives an enclosure at scale $2^{-128}$. Summing first over $n_1+n_2=n-k_0(m)$ and then over the modes with signs $(-1)^m$ gives the table of Computation~\ref{comp:mu}.

\emph{Packing several degrees in one integer.}
The products here and in Appendix~\ref{app:smooth} differ only in precision. For example, replace $a_i$ by $\sum_{n_1=0}^{250}a_i(n_1)B^{n_1}$ in the double sum. Its coefficient at $B^{n_1}$ is the required product for that degree. With $B=2^{576}$, its absolute value is at most $64^2\,2^{25}\,(2^{260})^2=2^{557}<B/2$. For the finer midpoints we pack the second degree instead, using $B=2^{1408}$ and the bound $64^2\,2^{25}\,(2^{676})^2=2^{1389}<B/2$. Adding $B/2$ at each position makes every digit nonnegative and smaller than $B$. Each digit can therefore be recovered exactly by division and reduction modulo $B$. The kernel verifies the intermediate products as well as the final sums.

\subsection{The energies of \texorpdfstring{$\fsm$}{f-sm}}\label{app:smooth}
Fix $0\le k\le250$ and put $E_d:=E_{\fsm}(2k+1-d,d)$. The head uses $0\le d\le D_k:=\min(2k+1,250-k)$. We compute the first $L_k+1$ entries individually, where
\[
   L_k:=\min\bigl(D_k,14+\lfloor k/3\rfloor\bigr).
\]
To enclose the rest, we use the fact that rotation redistributes energy within a total degree but preserves its sum.

\emph{The coefficients before rotation.}
For $0\le i\le k+1$, $0\le j\le k$, let
\[
   g_{ij}:=\frac1{k!}\bigl\langle\wick{z^{(i,\,j,\,k+1-i,\,k-j)}},\Tcell\bigr\rangle_{L^2(\gCC)} .
\]
By Lemma~\ref{lem:cell-hermite}, $g_{ij}=0$ unless $-17\le i-j\le18$. On this band put $m=i-j$, $n_1=\min(i,j)$ and $n_2=\min(k+1-i,k-j)$. Formula~\eqref{eq:I-lag} gives
\[
 g_{ij}=\frac{(-1)^{n_1+n_2}n_1!\,n_2!}{2^{24}k!}
   \sum_{u,v=0}^{63}c_{m+17,u,v}\,I_{n_1,|m|,u}\,I_{n_2,|1-m|,v}.
\]
We enclose this sum as in Appendix~\ref{app:overlaps}, using the finer midpoints at scale $2^{-608}$, whose product already carries the sign $(-1)^{n_1+n_2}$. Dividing the integer endpoints by $2^{680}$ with outward rounding leaves $560$ fractional bits after accounting for $2^{-24}$. Since $n_1+n_2\le k$, the remaining divisor $k!/(n_1!n_2!)$ is an integer. For example, if $[\ell,h]$ encloses the signed real component at this stage, the test for the proposed midpoint $r_{ij}$ is
\[
 [\ell,h]\subseteq[(r_{ij}-1)D,(r_{ij}+1)D],\qquad
 D=2^{48}k!/(n_1!n_2!).
\]
The factor $2^{48}$ converts from $560$ to $512$ fractional bits.
We use the same test for the imaginary component $s_{ij}$ and check that both integers have magnitude at most $2^{520}$. Thus
\[
 |2^{512}\RePart g_{ij}-r_{ij}|\le1,\qquad
 |2^{512}\ImPart g_{ij}-s_{ij}|\le1 .
\]

\emph{The individual energies.}
Charge one forces $a_1+a_2=k+1$ and $b_1+b_2=k$. Set $p=a_2$ and $q=b_2$. By Lemma~\ref{lem:smooth-hermite},
\begin{equation}\label{eq:energy-sm}
 \begin{aligned}
   E_d&=\frac1{k+1}\sum_{p+q=d}\binom{k+1}{p}\binom{k}{q}\,|A_{pq}|^2,\\
   A_{pq}&=\sum_{i=0}^{k+1}\chi(k+1-p,p;i)
                     \sum_{j=0}^k g_{ij}\,\chi(k-q,q;j),
 \end{aligned}
\end{equation}
where $0\le p\le k+1$ and $0\le q\le k$. Indeed the normalization factor is $(k!)^2/((k+1-p)!\,p!\,(k-q)!\,q!)$.

To compute~\eqref{eq:beta-def}, round the coefficients of both linear forms toward zero at scale $2^{-768}$.
Starting from $1$, multiply by the second form $a_2$ times and then by the first form $a_1$ times.
After each multiplication round to the nearest multiple of $2^{-640}$, breaking ties toward $+\infty$.

Each linear form has coefficient $\ell^1$ norm at most $5/4$, even after rounding.
In units of $2^{-640}$, step $n$ therefore multiplies the largest absolute error of a coefficient by at most $5/4$ and adds at most
$\tfrac12+2\cdot 2^{-128}(5/4)^{n-1}\le2$.
Summing the geometric series gives a bound of $8((5/4)^n-1)$ on the error.
Since $(5/4)^{251}\le2^{81}$, the integer coefficients have magnitude at most $2^{722}$ and error at most $2^{84}$.

Each real or imaginary dot product in~\eqref{eq:energy-sm} thus multiplies a vector of integers of magnitude at most $2^{520}$ and error at most one by a vector of these coefficients. With at most $252$ terms, the integer dot product has magnitude at most $2^{1250}$ and error at most
\[
  252\bigl(2^{722}+(2^{520}+1)2^{84}\bigr)\le 2^{731}.
\]
Dividing the inner sum by $2^{752}$ and rounding to the nearest integer gives $400$ fractional bits, with error at most $2^{731-752}+\tfrac12<1$ and magnitude at most $2^{520}$, as required for the outer sum. For the latter we divide by $2^{240}$ and round to the nearest integer, obtaining $800$ fractional bits with error at most $2^{731-240}+\tfrac12<2^{509}$. We enlarge the two components by this error and divide outward by $2^{512}$. After squaring and adding, multiplication by the binomial factors and outward division by $(k+1)2^{448}$ yield the summand at scale $2^{-128}$.

As in Appendix~\ref{app:overlaps}, the kernel checks many values at once. For example, the inner sums for all $q$ occupy successive $1536$-bit positions of one integer. The size bounds keep these positions separate, even after adding the rounding offsets. The checks at degree $2k+1$ verify the coefficient recurrences, the inner products, and the partial sums over blocks of $p$ in~\eqref{eq:energy-sm}. Finally they test that each resulting interval for $d\le L_k$ lies in its proposed enclosure.

\emph{The missing energy.}
For a complex vector $x=(x_0,\dots,x_n)$ the change of variables in~\eqref{eq:beta-def} satisfies
\[
 \sum_{p=0}^n\binom np\left|\sum_{j=0}^n\chi(n-p,p;j)\,x_j\right|^2
   =\sum_{j=0}^n\binom nj\,s_\eta^{2(n-j)}|x_j|^2 .
\]
Here is a direct proof. The case $n=0$ is immediate. At degree $n+1$, split the left side by Pascal's identity. Removing one factor of the first or the second linear form gives the two degree-$n$ sums with $x_j$ replaced, respectively, by
\[
  c_\theta x_{j+1}-s_\theta s_\eta x_j,\qquad
  s_\theta x_{j+1}+c_\theta s_\eta x_j .
\]
Their squared moduli add to $|x_{j+1}|^2+s_\eta^2|x_j|^2$. The induction hypothesis and Pascal's identity now give the right side at degree $n+1$.

Summing~\eqref{eq:energy-sm} over all $d$ counts each pair $(p,q)$ once. Applying the identity first to the $p$-sum and then to the $q$-sum gives
\[
  \sum_{d=0}^{2k+1} E_d
    =\frac{1}{k+1}\sum_{i,j}
         \binom{k+1}{i}\binom{k}{j}\,s_\eta^{2(2k+1-i-j)}|g_{ij}|^2 ,
\]
where the sum on the right can be restricted to the $36$ diagonals. In particular we need no rotated coefficients to evaluate the total.

For an integer upper bound take $u_0=2^{192}$ and $u_{h+1}=\lceil s_\eta^2u_h\rceil$. Then $u_h\ge2^{192}s_\eta^{2h}$. With the same band restriction, put
\[
  M_k:=\left\lceil
     \frac{\sum_{i,j}\binom{k+1}{i}\binom{k}{j}\,
        u_{2k+1-i-j}\bigl((|r_{ij}|+1)^2+(|s_{ij}|+1)^2\bigr)}
          {(k+1)2^{1088}}
     \right\rceil .
\]
Thus $2^{128}\sum_d E_d\le M_k$, since $1088=2\cdot512+192-128$. Whenever $L_k<D_k$, the kernel checks
\[
  M_k-\sum_{d=0}^{L_k}e^-_{2k+1-d,d}\le 2^{90}.
\]
Every $E_d$ is nonnegative, so the left side bounds $2^{128}E_d$ for each $d>L_k$, even when the head uses only part of the degree. This proves the common enclosure $[0,2^{-38}]$. In all, $\sum_{k=0}^{250}(L_k+1)=10508$ entries use~\eqref{eq:energy-sm} directly and $\sum_{k=0}^{250}(D_k-L_k)=10660$ use the common enclosure. The final check compares these degree-by-degree enclosures with the table indexed by $(d_1,d_2)$.

\subsection{The head}\label{app:head}
All polynomials are taken modulo $X^{251}$. An integer polynomial $\widetilde F$ \emph{represents} $F$ at scale $2^{-b}$ with error $e$ if $\sum_{k\le250}|2^{b}[X^k]F-[X^k]\widetilde F|\le e$. For an integer polynomial $A$ and an integer $D\ge1$, $A\div D$ divides the coefficients by $D$, rounding toward zero; then
\begin{equation}\label{eq:trunc}
  \lone{A\div D}\le\lone{A}/D,\qquad \sum_{k=0}^{250}\bigl|[X^k]A/D-[X^k](A\div D)\bigr|\le251 .
\end{equation}

\begin{lemma}\label{lem:fp-mult}
Let $\widetilde F_1$ represent $F_1$ at scale $2^{-b_1}$ with error $e_1$, and $\widetilde F_2$ represent $F_2$ at scale $2^{-b_2}$ with error $e_2$. If $\lone{F_2}\le1$, then $\widetilde F_1\widetilde F_2$ represents $F_1F_2$ at scale $2^{-b_1-b_2}$ with error $2^{b_2}\,e_1+\lone{\widetilde F_1}\,e_2$.
\end{lemma}

The lemma follows by adding and subtracting $2^{b_2}\widetilde F_1F_2$ and using submultiplicativity of the $\ell^1$ norm. For the polynomial $P$ of a channel ($P_p$ or $R_p$), set $S:=XP^2$. The algorithm rounds $P$ toward zero at scale $2^{-80}$, then forms $\widetilde S_1=(X\widetilde P^2)\div2^{80}$ and successively multiplies by $\widetilde S_1$, dividing by $2^{80}$ each time. This gives representations $\widetilde S_r$ of $S^r$ for $0\le r\le16$, with $\widetilde S_0=2^{80}$. They have norm at most $2^{80}$ and error at most $9000$. Each polynomial in Table~\ref{tab:cert} has at most $16$ nonzero coefficients, as verified by \texttt{checkSparse}.
Rounding each toward zero costs at most one unit, so $\widetilde P$ has error at most $16$.
Thus the error in $\widetilde S_1$ is at most $2\cdot16+251$ by Lemma~\ref{lem:fp-mult} and~\eqref{eq:trunc}. Each further multiplication adds at most $2\cdot16+2\cdot251$.

We evaluate $\sum_{j=0}^{255}C_jS^j$ by Horner's scheme in blocks of sixteen, padding the data with zeros. For inputs $\widetilde C_j$ at scale $2^{-128}$ set $\mathcal{A}_{16}=0$ and, for $\mathsf{b}=15,\dots,0$,
\begin{equation}\label{eq:block-horner}
  \mathcal{A}_{\mathsf{b}}:=\Bigl(2^{48}\,\mathcal{A}_{\mathsf{b}+1}\,\widetilde S_{16}+\sum_{r=0}^{15}\widetilde C_{16\mathsf{b}+r}\,\widetilde S_r\Bigr)\div2^{128}.
\end{equation}
For the reflected pair $\widetilde C_j=\mu_j^-$ and the channel polynomial is $(\mathcal A_0\widetilde P)\div2^{80}$. The phase channel uses the same formula with the inputs $\tilde r_j$ at scale $2^{-80}$, so we omit the factor $2^{48}$ and divide by $2^{80}$ in~\eqref{eq:block-horner}. The $\tilde r_j$ start at $\lfloor 2^{80}\pi_-/4\rfloor$ and follow the recurrence of $r_j$ with downward rounding.

For a smoothed channel, separate the even and odd values of $d_2$ in~\eqref{eq:head-sm}. The two families of inputs are
\[
  \widetilde C^{\mathrm{even}}_j=\sum_a e^-_{2j+1,2a}X^{3a},
  \qquad
  \widetilde C^{\mathrm{odd}}_j=\sum_a e^-_{2j,2a+1}X^{3a},
\]
where the sums range over the pairs in the table. The output is $(\mathcal A^{\mathrm{even}}_0\widetilde P)\div2^{80}-X\mathcal A^{\mathrm{odd}}_0$. This accounts for both the sign and the power of $X$ in~\eqref{eq:head-sm}.

Denote these six integer output polynomials by $U_p$. With $w_p=\mathsf w_p/10^{12}$ the final average is
\[
  \widetilde H=\Bigl(\sum_p\mathsf w_p U_p\Bigr)\div10^{12}.
\]
Kronecker substitution $X=2^{224}$ with balanced digits implements the polynomial arithmetic exactly.
The formal proof bounds each coefficient in magnitude by $2^{222}$ whenever the digits are read out.

\begin{lemma}\label{lem:block-err}
In~\eqref{eq:block-horner} suppose that $\sum_j\lone{\widetilde C_j}\le 2^{128}$ and that $\widetilde C_j$ represents $C_j$ with error $\epsilon_j$ at scale $2^{-128}$. Then $\lone{\mathcal A_{\mathsf b}}\le2^{80}$ at every step, and $\mathcal A_0$ represents $\sum_j C_jS^j$ at scale $2^{-80}$ with error at most
\[
    2^{-48}\sum_j\epsilon_j+16\cdot9251+9000 .
\]
For inputs at scale $2^{-80}$ the same statement holds with $2^{80}$ in the hypothesis and the factor $2^{-48}$ replaced by $1$.
\end{lemma}

\begin{proof}
At step $\mathsf b$ the accumulator represents $\sum_{j=16\mathsf b}^{255} C_j S^{j-16\mathsf b}$ at scale $2^{-80}$.
Its norm divided by $2^{80}$ is bounded by the sum of the norms of the inputs processed so far, divided by their scale factor.
This follows by induction from~\eqref{eq:trunc} and $\lone{\widetilde S_r}\le2^{80}$.
By Lemma~\ref{lem:fp-mult}, propagating the previous accumulator adds at most $9000$ units of error per step, and division adds at most $251$.
The products of the inputs with the powers contribute their rescaled input errors plus at most $9000$ units over all blocks, by the same norm bound on the inputs.
\end{proof}

\begin{proposition}\label{prop:head-sound}
Choose arbitrary values in the intervals of Computations~\ref{comp:mu} and~\ref{comp:energies}, and let $\tilde h^{(p)}_k$ be the resulting coefficients in Computation~\ref{comp:head}.
At scale $2^{-80}$, each $U_p$ represents $\sum_{k\le250}\tilde h^{(p)}_k X^k$ with error at most $19\cdot10^{16}$.
The mixture $\widetilde H$ represents $\sum_pw_p\sum_{k\le250}\tilde h^{(p)}_kX^k$ with error at most $19\cdot10^{16}+251$.
Consequently~\eqref{eq:head-int} implies~\eqref{eq:head-all}.
\end{proposition}

\begin{proof}
For either parity of the energy table, Computation~\ref{comp:head}(a) gives the norm hypothesis of Lemma~\ref{lem:block-err}, and each entry contributes at most $2^{90}$ to the input error. Thus the error in each Horner sum is at most
\[
  21168\cdot2^{42}+16\cdot9251+9000 < 94\cdot10^{15} .
\]
For the reflected pair, the rescaled input error is at most $251\cdot2^{48}/2^{48}=251$. For the phase channel the kernel checks $\sum_j|\tilde r_j|\le2^{80}$. By~\eqref{eq:pi}, the initial error is at most $3025$ and the recurrence adds at most one unit per step, giving a total input error of at most $\sum_{j=0}^{250}(3025+j)<800000$. The same bound of $94\cdot10^{15}$ therefore applies to both of these Horner sums as well.

The final multiplication by $\widetilde P$ and division by $2^{80}$ add at most $16+251$ units by Lemma~\ref{lem:fp-mult}. The error of a smoothed channel, at most $2\cdot94\cdot10^{15}+267$, therefore lies below $19\cdot10^{16}$. The weights form a convex combination, and rounding the mixture adds at most $251$ units. The center costs at most one more unit. Since $19\cdot10^{16}+252<2\cdot10^{17}$, the triangle inequality gives~\eqref{eq:head-all}.
\end{proof}

\emph{Two more estimates from the same integers.}
To obtain~\eqref{eq:readouts}, write $z=U_p(B)$ with $B=2^{224}$.
Each accumulator $\mathcal A_0$ has norm at most $2^{80}$ by Lemma~\ref{lem:block-err}.
Multiplication by $\widetilde P$ followed by division by $2^{80}$ preserves this bound by~\eqref{eq:trunc}, since $\lone{\widetilde P}\le2^{80}$.
Even for a smoothed channel, which combines two accumulators, we therefore have $\lone{U_p}\le2\cdot2^{80}$.
The second balanced digit of $z$ is $[X]U_p$.
For the alternating sum use $z\equiv U_p(-1)\pmod{B+1}$.
The norm bound makes $U_p(-1)$ the unique representative in $[-2^{81},2^{81}]$.
After scaling by $10^8/2^{80}$, the kernel checks that these two integers lie within one unit of $a_p,b_p$, respectively.
Both linear functionals have norm one on coefficient $\ell^1$.
The preceding error bound thus adds at most $10^8\cdot19\cdot10^{16}/2^{80}<16$ units to either estimate.

\subsection{Taylor models on the circle}\label{app:taylor}
The files in \path{Haagerup/ContourChecks/} partition $[0,1]$ into dyadic subintervals $[\sigma_0-\varepsilon,\sigma_0+\varepsilon]$.
On each subinterval use the coordinate $u=(\sigma-\sigma_0)/\varepsilon$.
A \emph{Taylor model} consists of an integer quadratic $\mathfrak a$ and an integer remainder $\mathfrak r\ge0$ such that
\[
  |2^{64}g(\sigma_0+\varepsilon u)-\mathfrak a(u)|\le \mathfrak r
  \qquad(-1\le u\le1).
\]
We add models termwise. To multiply $(\mathfrak a,\mathfrak r)$ and $(\mathfrak b,\mathfrak s)$, write $\mathfrak c=\mathfrak a\mathfrak b$ and keep the three coefficients $\lfloor\mathfrak c_j/2^{64}\rfloor$ for $0\le j\le2$.
The new remainder is
\[
 3+\left\lceil
 \frac{|\mathfrak c_3|+|\mathfrak c_4|
       +\mathfrak r\lone{\mathfrak b}+\mathfrak s\lone{\mathfrak a}
       +\mathfrak r\mathfrak s}{2^{64}}\right\rceil .
\]
The three units cover rounding, and $|u|\le1$ bounds the contribution of the discarded terms and the input errors.
We certify positivity by checking
$\mathfrak a_{\min}=\mathfrak a_0-|\mathfrak a_1|-|\mathfrak a_2|-\mathfrak r>0$.

To enclose $1/g$, propose an integer quadratic $\mathfrak p$ and compute a model $(\mathfrak d,\mathfrak t)$ of the residual $1-g\,2^{-64}\mathfrak p$.
Dividing by the lower bound for $g$ shows that $\mathfrak p$ is a model of the reciprocal with remainder
\[
 \left\lceil 2^{64}\frac{|\mathfrak d_0|+|\mathfrak d_1|+|\mathfrak d_2|+\mathfrak t}{\mathfrak a_{\min}}\right\rceil .
\]

In both circle computations set $t=t_\varrho(\sigma)$ and $\Gamma=\Gamma_p(t)$.
For Computation~\ref{comp:reg} take $\varrho=r_{\mathrm{reg},p}$.
To prove $I\pm\RePart\Gamma_p$ positive definite, test the upper left entry and determinant of each matrix.
For diagonal channels $2,3,4$ the tests reduce to $1\pm\RePart\gamma>0$ for the scalar $\gamma$ specified below.

For Computation~\ref{comp:mean} take $\varrho=\varrho_p$ and $\beta=\beta_p$.
For $p\in\{0,1,5\}$ we first verify $|\det(I\mp\Gamma)|^2>0$ and compute both inverses.
Write $\mathsf G_\pm=\RePart((I\mp\Gamma)^{-1})-\beta I=\sZ\pm\sC_r$.
We check positive definiteness of $\sZ=(\mathsf G_++\mathsf G_-)/2$ and then of
\[
  \mathsf G_-\sZ^{-1}\mathsf G_+
  =\sZ-\sC_r\sZ^{-1}\sC_r=\sT.
\]
This certifies admissibility. Using $\sT+2\sE=\sZ+\sC_i\sZ^{-1}\sC_i$, we also verify positive lower bounds for $\det(\sT+\beta I)$ and $\det(\sT+2\sE+\beta I)$.
A reciprocal model $(\mathfrak p,\mathfrak r)$ for $1/((1+\sigma^2)\Lambda_\beta(\Gamma))$ now gives, for every $g$ as in Computation~\ref{comp:mean},
\begin{equation}\label{eq:leaf-int}
  \int_{\sigma_0-\varepsilon}^{\sigma_0+\varepsilon}g(\sigma)\,d\sigma\;\le\;\frac{\varepsilon}{2^{64}}\Bigl(2\mathfrak{p}_0+\tfrac23\mathfrak{p}_2+2\mathfrak{r}\Bigr),
\end{equation}
and the sum over the partition is checked to be at most $\frac14\cdot3.14159265358979323846\cdot B_p$, which is less than $\frac\pi4B_p$. For $p\in\{2,3,4\}$, $\Gamma_p(t)$ is $\diag(\gamma,0)$ or $\diag(-\gamma,\gamma)$ with $\gamma=tP_2(t^2)$ or $tR_p(t^2)$, and the following lemma reduces everything to scalars.

\begin{lemma}\label{lem:lambda-scalar}
Let $\gamma=x+\ii y\in\C$ and $\beta>0$. Put $\upsilon_0:=1-x^2+y^2$ and, when $\upsilon_0>0$, set $\omega:=y^2/\upsilon_0$ and $\varsigma:=\upsilon_0+4x^2\omega$. Suppose that
\begin{equation}\label{eq:scalar-gates}
  \upsilon_0>0,\qquad1-\beta\varsigma>0,\qquad1-2\beta-\omega+\beta^2\varsigma>0 .
\end{equation}
Write $\lambda_\beta(\gamma):=(1-\beta-\omega)(1+y^2-\beta\upsilon_0)/(1-\beta\varsigma)$.
Then $(\diag(-\gamma,\gamma),\beta)$ is admissible and its Schur denominator is
$16\beta^2\lambda_\beta(\gamma)^2$. If also $\beta<1$, then $(\diag(\gamma,0),\beta)$ is admissible with denominator $16\beta^2(1-\beta)\lambda_\beta(\gamma)$.
\end{lemma}

\begin{proof}
Work in the $\gamma$ coordinate. Write $d=|1-\gamma^2|^2=\upsilon_0\varsigma>0$.
Taking real and imaginary parts of $\sA=(1-\gamma^2)^{-1}$ and $\sC=\gamma\sA$ gives
\[
 \RePart\sA=\frac1{\varsigma},\qquad
 (\RePart\sA)^2-\sC_r^2=\frac{1-x^2}{d},\qquad
 (\RePart\sA)^2+\sC_i^2=\frac{1+y^2}{d}.
\]
Thus $\sZ=1/\varsigma-\beta>0$. Using $(1-x^2)/\upsilon_0=1-\omega$ we obtain
\[
 \sT=\frac{\sZ^2-\sC_r^2}{\sZ}
     =\frac{1-2\beta-\omega+\beta^2\varsigma}{1-\beta\varsigma}>0,\qquad
 \sT+2\sE+\beta=\RePart\sA+\frac{\sC_i^2}{\sZ}
     =\frac{1+y^2-\beta\upsilon_0}{\upsilon_0(1-\beta\varsigma)} .
\]
The contribution of this coordinate to the product in Definition~\ref{def:schur} is therefore
\[
  d\,\sZ\,(\sT+\beta)(\sT+2\sE+\beta)=\lambda_\beta(\gamma).
\]
Changing $\gamma$ to $-\gamma$ leaves all these quantities unchanged.
For a zero coordinate and $\beta<1$, both $\sZ$ and $\sT$ equal $1-\beta>0$ and the contribution is $\lambda_\beta(0)=1-\beta$.
Multiplying the two contributions by $16\beta^2$ proves both formulas.
\end{proof}

The computation checks that models of $\upsilon_0$, $1-\beta\varsigma$, $1-2\beta-\omega+\beta^2\varsigma$, $1-\beta-\omega$ and $1+y^2-\beta\upsilon_0$ have positive lower bounds, and bounds the integral by~\eqref{eq:leaf-int} as before.

\section{The Lean package}\label{app:lean}

The \href{https://doi.org/10.5281/zenodo.25415809}{ancillary directory} \path{anc/} is a self-contained Lean~4 package with Mathlib \texttt{v4.36.0} and a pinned toolchain. It proves Theorem~\ref{thm:main} without hypotheses. The sources include the certificate data and the procedures for generating intermediate values, each checked against its defining equations or inequalities.

\subsection{The statement}
\path{Haagerup/Statement.lean} defines \texttt{scalarOpt}~$A$ and \texttt{vectorOpt}~$A$ (the quantities $C(A)$ and $V(A)$, over unimodular scalars and over unit vectors of $\C^\iota$ for all finite types $\iota$), \texttt{IsBound}~$K$ ($V(A)\le K\,C(A)$ for every finite complex matrix $A$), \texttt{complexGrothendieckConstant} (the infimum of such $K$) and \texttt{gammaDagger} ($\int_0^{\pi/2}\cos^2t/\sqrt{1+\sin^2t}\,dt$). Lean also covers empty matrices, for which both optima vanish.
The six main theorems belong to the namespace \texttt{Haagerup}.
The first is in \path{Haagerup/CertCheck.lean} and the other five are in \path{Haagerup.lean}.
\begin{quote}\footnotesize\ttfamily
theorem isBound\_cert : Statement.IsBound (1 / ((cCertQ : $\R$) - (deltaCertQ : $\R$)))\\[2pt]
theorem certificate\_value :\\
\hspace*{2em}1 / ((cCertQ : $\R$) - (deltaCertQ : $\R$)) = 10 \^{} 24 / 711967553274152967940951\\[2pt]
theorem isBound : Statement.IsBound (140456 / 100000 : $\R$)\\[2pt]
theorem constant\_le : Statement.complexGrothendieckConstant $\le$ 140456 / 100000\\[2pt]
theorem inv\_gammaDagger\_gt :\\
\hspace*{2em}(140456 / 100000 : $\R$) < 1 / Statement.gammaDagger\\[2pt]
theorem constant\_lt\_inv\_gammaDagger :\\
\hspace*{2em}Statement.complexGrothendieckConstant < 1 / Statement.gammaDagger
\end{quote}
Here \texttt{cCertQ} and \texttt{deltaCertQ} are $\ccert$ and $\dcert$ of~\eqref{eq:cert-consts} (\path{Haagerup/Parameters.lean}). Theorem~\ref{thm:cert} is split into \texttt{certificate\_slope}, which proves summability, domination and $D(H)\ge\ccert-\dcert$, and \texttt{isBound\_cert}, which applies transfer.
The theorem \texttt{certificate\_value} evaluates the reciprocal. The last four statements give Theorem~\ref{thm:main}.

\subsection{The files}
The following files connect the statements in the paper with the proofs and calculations in the package.
\begin{itemize}\raggedright
\item \path{Haagerup/UnitBall.lean} reduces the vector supremum in~\eqref{eq:CV-def} to finite-dimensional unit vectors. For scalars see \texttt{norm\_pairing\_le\_scalarOpt} in \path{Haagerup/ChaosRealise.lean}.
  \item \path{Haagerup/Transfer.lean} proves Lemma~\ref{lem:transfer} (\texttt{transfer}), absolute summability in~\eqref{eq:bivar-kernel} (\texttt{summable\_abs\_bivarKernel}), Lemma~\ref{lem:banded} and the Cauchy--Schwarz step of Lemma~\ref{lem:hardy} (\texttt{hardy\_tail}).
  \item \path{Haagerup/GaussianCore.lean} and \path{Haagerup/ChaosRealise.lean} cover Section~\ref{sec:prelim}, Lemmas~\ref{lem:lift}, \ref{lem:proj}, \ref{lem:smooth-basic}, \ref{lem:smooth-hermite} and~\ref{lem:phase-energy}.
  For Proposition~\ref{prop:channel}, follow the construction from \texttt{Bm\_polyKernel} through \texttt{rounding\_diskKernel} to \texttt{DiskKernel.dominated}.
  \item \path{Haagerup/Alternating.lean} and \path{Haagerup/PhaseCeiling.lean} prove the alternating and phase ceilings. The files \path{Haagerup/Mixture.lean} and \path{Haagerup/Unimodular.lean} treat arbitrary weights and approximation by unimodular maps in Section~\ref{sec:remarks}.
  \item \path{Haagerup/CellMap.lean} and \path{Haagerup/CellHermite.lean} prove Lemmas~\ref{lem:cell-basic}, \ref{lem:sos}, \ref{lem:cell-hermite} and~\ref{lem:anti}, Proposition~\ref{prop:mu} and the energy formula~\eqref{eq:energy-sm} (\texttt{smoothed\_energy\_eq}).
  The identity \texttt{tig\_bivarKernel\_eq} combines the reflected channel formula with the cell overlaps.
  \item \path{Haagerup/CellPacking.lean} and \path{Haagerup/PackedDot.lean} implement the exact integer calculation for Computation~\ref{comp:sos}. The theorem \texttt{CellPacking.total\_eq} identifies the packed calculation with the left side of~\eqref{eq:sos-cond}.
  \item \path{Haagerup/CellOverlapCore.lean} and \path{Haagerup/LagCertificate.lean} justify the Laguerre recurrences and the two midpoint scales. The files \path{Haagerup/ModePacking.lean} and \path{Haagerup/SmoothPacking.lean} identify the packed products with the sums over cells. The files \path{Haagerup/Tiger*.lean} check the contributions of the reflected pair and their signed sum.
  \item \path{Haagerup/ChiGamma.lean}, \path{Haagerup/ChiProduct.lean}, \path{Haagerup/ChiEnergy.lean} and \path{Haagerup/SmoothedEnergy.lean} bound the errors in the two matrix products and the individual energies. The total energy identity is \texttt{smoothed\_energy\_total} in \path{Haagerup/ChiIsometry.lean}. The files \path{Haagerup/ChiMass.lean} and \path{Haagerup/ChiResidual.lean} turn it into the common enclosure for the remaining entries.
\item \path{Haagerup/ChiBatch.lean} checks the blocks. The degree checks and table comparison enter \texttt{ChiPacked.table\_sound} in \path{Haagerup/ChiTable.lean}. The two tables meet in \path{Haagerup/VerifiedOverlaps.lean}.
  \item \path{Haagerup/SchurGaussian.lean}: Lemma~\ref{lem:schur} (\texttt{norm\_HholPair\_sq\_le}).
  \item \path{Haagerup/SchurHardy.lean}, \path{Haagerup/TaylorHardySound.lean}, \path{Haagerup/ContourChecks/}: Lemmas~\ref{lem:kerpos}--\ref{lem:six-corr} and~\ref{lem:symm}, the continuation and Parseval steps of Lemma~\ref{lem:hardy}, the Taylor models of Appendix~\ref{app:taylor}, the mean-square bounds of Proposition~\ref{prop:tails} (\texttt{hardy\_smoothed\_channel\_tm}, \texttt{hardy\_phase\_channel\_tm}, \texttt{hardy\_anti\_channel\_tm}), and the twelve checks of Computations~\ref{comp:reg} and~\ref{comp:mean}.
  \item \path{Haagerup/HeadCheck.lean}, \path{Haagerup/FastHeadSound.lean}: Computation~\ref{comp:head} and Appendix~\ref{app:head}, and the combination of head and tails (\texttt{convex\_residual\_head}).
  \item \path{Haagerup/HeadReadout.lean} and \path{Haagerup/HeadSamples.lean} recover the two rows in~\eqref{eq:readouts}. The file \path{Haagerup/ChannelBounds.lean} combines these intervals with the weights and tail bounds. See \texttt{certificate\_readouts} for the estimates on the six channels.
  \item \path{Haagerup/GammaDagger.lean} proves Lemma~\ref{lem:gd-upper} (\texttt{gammaDagger\_bounds}).
  \item \path{Haagerup/ReflectedSlope.lean} proves Proposition~\ref{prop:reflected-slope} (\texttt{reflected\_slope\_lt}). The bounds on $\mu_0,\mu_1$ follow from \texttt{tig\_mu\_ok} in \path{Haagerup/VerifiedTiger.lean}.
  \item \path{Haagerup/CertCheck.lean}, \path{Haagerup/Parameters.lean}, \path{Haagerup/Data/}: the parameters of Table~\ref{tab:cert}, the cell tables with their witnesses, the tables of Computations~\ref{comp:mu} and~\ref{comp:energies}, and the assembly (\texttt{isBound\_cert}).
\item \path{Haagerup/RealOpaque.lean} keeps real arithmetic opaque during elaboration.
\item \path{HaagerupKernel/} contains the integer and interval checkers. They run without Mathlib. The code and scripts are distributed under Apache~2.0 (\path{LICENSE}).
  \item \path{scripts/README.md} describes the independent computations and their recorded outputs. Scripts 01, 02, 03, 05 and 07 use exact arithmetic for the rational parts. Scripts 04 and 06 also use floating point for numerical checks. The Lean proof uses none of these scripts.
\end{itemize}
To check the proof with the pinned toolchain, run \texttt{lake exe cache get} and \texttt{lake build} in \path{anc/}.

\subsection{What is trusted}
Lean's kernel checks every estimate the proof uses from the eight computations. It verifies large tables one piece at a time by reducing closed integer expressions with \texttt{decide +kernel}. Auxiliary programs can supply intermediate values, but every such value used in the proof must pass the corresponding equality or inequality check.

\begin{samepage}
To audit the dependencies, run the following command in \path{anc/}.
\begin{quote}\ttfamily
lake env lean Axioms.lean | python3 check\_axioms.py
\end{quote}
\end{samepage}
The checker audits the main results, the additional statements in Section~\ref{sec:remarks} and the supporting lemmas and certificates listed in \path{Axioms.lean}.
It permits only \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}, and requires \path{native.txt} to be empty.
No result of \texttt{native\_decide} is assumed.

\subsection{Reading the formal proofs}
\begingroup\raggedright
\emph{Transfer and the certificate.}
Lean first combines the head and tail estimates to obtain~\eqref{eq:budget-split}.
The theorem \texttt{certificate\_allowance} proves the exact equality of Computation~\ref{comp:rat}(4).
The same residual estimate gives both the slope bound and the transfer inequality.

\medskip
\emph{Gaussian channels.}
In Lemma~\ref{lem:proj}, \texttt{map\_pairProj} treats an orthonormal pair.
The general case uses \texttt{exists\_decomp} to resolve the second vector along the first and an orthogonal direction, then \texttt{projC\_linear} to pass to the projections.
The formal \texttt{energy} sums over all multi-indices of a given bidegree, which is equivalent by Lemma~\ref{lem:charge}.
The phase identity \texttt{phase\_channel\_eq} works for every $Q$ because the second coordinate has degree zero.
The smoothing in~\eqref{eq:smooth-map} integrates over $\gCC$ with one unused coordinate.
The formal Laguerre polynomials carry the sign $(-1)^n$.

\medskip
\emph{Continuation.}
The names for $\Theta_{F,G}[\Gamma]$, $\Gamma_p(t)$ and $\Lambda_\beta$ are \texttt{HholPair}, \texttt{RtGen} and \texttt{gaussDenominator}.
Lean uses the conclusion of Lemma~\ref{lem:kerpos} (\texttt{KerPos}) in place of membership in $\Om$.
For Lemma~\ref{lem:maxprinc} it applies the maximum modulus principle to $\exp(\pm v^{\mathsf T}\Gamma(t)v)$.
The pointwise bound uses $\beta>0$ and positive definiteness of $\sZ,\sT$ directly.
For Computation~\ref{comp:mean}, \texttt{Q1\_cert\_of\_sumSimpsonPart} bounds the integral of every continuous function below the certified integrand on $[0,1]$.
Lean applies this comparison directly to the squared correlation with the change-of-variable weight.

\medskip
\emph{Alternating sums and obstructions.}
In \path{Haagerup/Alternating.lean}, \texttt{slope\_mix\_le} proves Proposition~\ref{prop:nogo} and \texttt{alternating\_bivarKernel} evaluates the series at $-1$.
In \path{Haagerup/PhaseCeiling.lean}, \texttt{phase\_series\_eq\_integral} and \texttt{phase\_mix\_ceiling} give Proposition~\ref{prop:phase-ceiling}.
The two-coefficient proof in \path{Haagerup/ReflectedSlope.lean} shares the overlap certificate with the main theorem.
In \path{Haagerup/CertCheck.lean}, \texttt{channel\_ceilings} and \texttt{certificate\_cancellation} give the numerical estimates of Remarks~\ref{rem:W-tig} and~\ref{rem:cancel}, and \texttt{certificate\_ceiling} bounds the gap for the fixed weights.
The file \path{Haagerup/Mixture.lean} proves that both groups must receive positive weight (\texttt{both\_groups\_needed}) and gives the limit for arbitrary mixtures of the three families (\texttt{family\_transfer\_floor}).

\medskip
\emph{Unimodular maps.}
The proof of Proposition~\ref{prop:unimodular} uses \texttt{exists\_bivarKernel\_approx} in \path{Haagerup/Alternating.lean} to pass from convergence of the energies to convergence in $\ell^1$.
The theorem \texttt{Waves.unimodular\_mixture} in \path{Haagerup/Unimodular.lean} constructs the approximating channels.
The final application to the six fixed weights is \texttt{unimodular\_certificate}.

\par\endgroup

\section*{Use of AI tools}
The author used Claude (Anthropic), GPT (OpenAI) and Gemini (Google) extensively to develop the argument, search for the certificate, formalize the proofs in Lean and edit the manuscript.
The author takes responsibility for the content.
The search is recorded in the project repository~\cite{Gal26}.
The verification is independent of that search and can be reproduced from the accompanying Lean package alone (Appendix~\ref{app:lean}).

\end{document}